\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{23,64,109}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={The half twist on open Deligne-Lusztig varieties of type E8},
  pdfauthor={Yifeng Zhang}]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\sh}[1]{\langle #1\rangle}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal F}
\newcommand{\cA}{\mathcal A}

\newcommand{\cM}{\mathcal M}

\newcommand{\one}{\mathbf 1}

\newcommand{\id}{\mathrm{id}}

\newcommand{\ot}{\otimes}
\newcommand{\HT}{\mathsf T}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\wc}{\mathsf b}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\pos}{pos}

\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]
\title{The half twist on open Deligne--Lusztig varieties\\of type \(E_8\)}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Digne, Michel and Rouquier conjectured a translation formula for the
cohomology of Deligne--Lusztig varieties under the positive lift of
a central longest element.
The formula holds for weighted Euler characteristics, where two
consecutive cohomological degrees can cancel.
For the signed reflection character of split type \(E_8\), we express
the multiplicity for every positive braid by a complex over the
zigzag algebra and prove that the half twist changes the parameter
from \(q\) to \(-q\) after the prescribed translation.
An infinite family of ordinary positive braids, beginning in length \(36\), gives counterexamples
at \(q=2\), with exactly one extra copy in each of two consecutive
degrees of the same weight.
\end{abstract}

\section{Introduction}\label{sec:intro}
Deligne and Lusztig attached a variety to a relative position between
a Borel subgroup and its Frobenius image \cite{DL}.
The alternating character of this cohomology is a basic ingredient
of the classification of the unipotent characters \cite{Lusztig}.
The calculation for a Coxeter element already illustrates how much
more information one obtains by keeping the individual cohomology
groups and Frobenius eigenvalues \cite{Cox}.
Brou\'e, Malle and Michel related the change of sign in a field
parameter to a signed permutation of unipotent characters
\cite[Theorem~3.3]{BMM}.
Digne, Michel and Rouquier extended the geometric construction to
positive braids and to galleries in which some relative positions
are allowed to specialize \cite{DMR}.
Their Conjecture~3.3.26 asks how translation by
the half twist affects the character label and the two
gradings.

They prove the proposed identity for weighted Euler
characteristics \cite[Proposition~3.3.27]{DMR}.
Bonnaf\'e, Dudas and Rouquier proved the cohomological translation
theorem for the full twist \cite[Theorem~4.2]{BDR}.
The weight refinement is discussed in \cite[\S7]{ZFull}.
For the half twist, the comparison of split and unitary galleries
in \cite{ZGall} gives a common complex in type \(A\) and equality
for several classes of words. Attaching maps for partial
compactifications of Coxeter galleries are studied in \cite{ZCuts}.
In the present problem every step has exact simple relative
position. Even with this restriction, keeping the matrices of
the attaching maps will be essential.

The algebraic ingredients have several antecedents.
Huerfano and Khovanov constructed braid actions on categories of
modules over zigzag algebras \cite{HK}.
Licata and Queffelec studied the resulting actions in simply laced
finite type \cite{LQ}, and Grant studied lifts of longest elements
for type \(A\) actions by spherical twists \cite{Grant}.
The small quotient of the category of Soergel bimodules and its
representations were studied in \cite{KMMZ,MT}.
For traces of graded categories and their relation to Hochschild
homology we refer to \cite{BPW,Lip,GHW}.
The conjugation action of a Rouquier complex for the longest element
is treated in \cite{EH}, while \cite{Eteve} constructs a category
interpolating unipotent representations as the field size varies.
Here a small category of flag correspondences suffices to identify
the cohomology functor, including its values on all maps used to
impose open conditions.

Let \(G\) be split of type \(E_8\) over \(\F_q\), with Frobenius
\(F\), and set \(\Gamma=G^F\).
Write \(W\) for its Weyl group, \(w_0\) for the longest element
and \(\Delta\) for the positive braid defined by any reduced
expression for \(w_0\).
Write a digit \(i\) for the positive braid generator lifting the
simple reflection \(s_i\). We use the following numbering.
\[
\begin{array}{ccccccccccccc}
 &&&&2\\[-2pt]
 &&&&\vert\\[-2pt]
4&\!-\!&3&\!-\!&1&\!-\!&5&\!-\!&6&\!-\!&7&\!-\!&8
\end{array}
\]
For a word \(b\), let \(X(b)\) be the variety of galleries of
complete flags with successive positions exactly as in \(b\),
ending at the Frobenius image of the initial flag.
For an irreducible character \(\eta\) of \(\Gamma\) let
\(P_\eta(b;h,t)\) record its multiplicities in compactly supported
cohomology, with \(h\) marking the degree and \(t\) marking
half the weight.
Let \(V\) be the reflection representation of \(W\), let
\(\chi=\det_V\ot V\), and write \(\rho=R_\chi\) for the associated
almost character, the average of the Deligne--Lusztig characters
\(R_w\) weighted by \(\chi(w)\). We shall prove that \(\rho\) is
irreducible and fixed by the unsigned Ennola involution.
For this character the proposed translation factor is
\(h^{121}t^{15}\). We use \(\mathbf 1_{\{D\}}\) for the
indicator of a condition \(D\).

\begin{theorem}\label{thm:main}
Let
\[
 \wc=782123\,151231\,436512\,315765\,123157\,765126,
 \qquad
 P_0=h^{36}t^3+2h^{37}t^6+h^{38}t^8 .
\]
For every prime power \(q\) and every integer \(r\geq 0\),
\begin{equation}\label{eq:main}
 \frac{P_\rho(\Delta^r\wc;h,t)}{h^{121r}t^{15r}}
   =P_0+
   \begin{cases}
      (h^{36}+h^{37})t^5,& q=2\ \text{and }r\text{ odd},\\
      0,&\text{otherwise}.
   \end{cases}
\end{equation}
Replacing \(77\) in \(\wc\) by \(7^m\) for any \(m\ge2\)
gives a word for which the difference between the two
normalized sides at \(r=1\) and \(r=0\) is
\(\mathbf 1_{\{q=2\}}h^{34+m}(1+h)t^5\).
In particular, the restriction of Digne--Michel--Rouquier
Conjecture~3.3.26 to ordinary positive braids is false.
\end{theorem}

At \(q=2\), the two extra copies in \(X(\Delta\wc)\) have
degrees \(157,158\) and weight \(40\). The corresponding
degrees \(36,37\) in \(X(\wc)\) have no copy of weight \(10\).
The difference vanishes on setting \(h=-1\).
Setting \(h=t=1\) gives total multiplicities \(6\) and \(4\),
respectively, so forgetting weights still detects the difference.

Section~\ref{sec:pre} specifies the input from Deligne--Lusztig
theory and the geometry of flag correspondences.
Section~\ref{sec:label} isolates the character by an elementary
argument with the reflection representation.
Section~\ref{sec:column} constructs the zigzag action.
Section~\ref{sec:trace} identifies the multiplicity complex for
an arbitrary open word.
Section~\ref{sec:delta} determines the action of the half twist
on that complex.
Section~\ref{sec:cert} gives the integer matrices and minors
that prove \eqref{eq:main}.
Section~\ref{sec:family} proves that every word obtained by
replacing the consecutive pair \(77\) in \(\wc\) by
\(7^m\), \(m\ge2\), gives the same discrepancy up to a
cohomological shift. Appendix~\ref{sec:mesh} gives a
second derivation of the two exceptional degrees via paths in
the derived preprojective algebra \cite{MY,AIRT,IRRT}.
Appendix~\ref{sec:direct} computes the relevant differential
of the word of length \(156\) directly, independently of the
half-twist action in Section~\ref{sec:delta}.

\section*{Use of AI}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:pre}

\subsection{Galleries and weights}
Let \(p\) be the characteristic of \(\F_q\), take an auxiliary prime
\(\ell\ne p\), and put \(K=\overline{\mathbb Q}_{\ell}\).
All varieties below are over \(\overline{\F}_p\), with their indicated
rational structures. We take \(G\) to be the connected simple group
of type \(E_8\). Its flag variety \(\cB\) has dimension
\(N=120\), the number of positive roots. The root system consists
of the \(112\) vectors \(\pm e_i\pm e_j\) for \(i<j\) and the \(128\)
half-sums of the eight orthonormal vectors with an even number of
minus signs. The longest element is \(-1\). We also give a word
for it in Lemma~\ref{lem:coxword}.
The simple roots \(\alpha_i\) have squared length two. The scalar
product of distinct simple roots is \(-1\) on an edge and zero
elsewhere. We write \(i\sim j\) for an edge.

The relative position \(\pos(B,C)\) of two flags is the element
of \(W\) indexing their diagonal \(G\)-orbit in \(\cB^2\).
The positive braid monoid has generators \(i\), relations
\(ij=ji\) for distinct nonneighbours, and \(iji=jij\) for
neighbours. For a word \(b=i_1\cdots i_n\) let
\[
 X(b)=\{(B_0,\ldots,B_n)\in\cB^{n+1}\mid
 B_n=F(B_0),\ \pos(B_{r-1},B_r)=s_{i_r}\text{ for }1\le r\le n\}.
\]
It has the diagonal action of \(\Gamma\). The empty word gives
the finite set \(\cB^F\). A reduced block with product \(w\)
can be replaced by the single relative position \(w\), by the
length-additive orbit isomorphism \cite[\S2]{DMR}. In particular
\(X(b)\) depends up to isomorphism on the braid.
We use the elementary Coxeter group facts that reduced
expressions are connected by braid moves, that appending
\(i\) increases length exactly when the preceding product
sends \(\alpha_i\) to a positive root, and that a right
descent \(i\) may be taken as the final letter of a reduced
expression \cite[\S\S1.6--1.7 and 8.1]{Humphreys}.
For \(I\) a subset of the vertices, let \(\pi_I:\cB\to\cP_I\)
forget the positions in \(I\), so that the fibre is the flag
variety of the corresponding Levi subgroup. A closed step of
type \(I\) imposes \(\pi_I(B)=\pi_I(C)\), or equivalently
\(\pos(B,C)\in W_I=\langle s_i:i\in I\rangle\).
A closed step of type \(\{i\}\) is called a panel. We use closed
steps to compute the cohomology of the open galleries.

For an irreducible \(K\Gamma\)-module \(\eta\) set
\begin{equation}\label{eq:P}
 P_\eta(b;h,t)=
 \sum_{d,j}h^dt^{j/2}\dim_K\Hom_\Gamma
 \bigl(\eta,\Gr^W_j H_c^d(X(b),K)\bigr).
\end{equation}
We use the same convention for closed steps. The superscript \(W\)
on the filtration denotes weights. Weight \(j\) means that the
Frobenius eigenvalues have complex absolute value \(q^{j/2}\).
This agrees with \cite[\S3.3.5]{DMR}.
We use the basic weight formalism of \cite{WeilII,BBD}.
Smooth proper varieties have cohomology of degree \(j\) pure of
weight \(j\). A Frobenius-equivariant map between pure spaces of
distinct weights is zero. Taking a multiplicity over \(K\Gamma\)
is exact.

\subsection{Character formulas}
For \(w\in W\), set
\(R_w=\sum_d(-1)^d[H_c^d(X(w),K)]\).
The irreducibles occurring with nonzero coefficient in some \(R_w\)
are the unipotent characters. For \(\psi\in\Irr W\) set
\[
 R_\psi=\frac1{|W|}\sum_{w\in W}\psi(w)R_w,\qquad
 c_{\psi\eta}=\langle R_\psi,\eta\rangle_\Gamma .
\]
The subscript on \(R\) distinguishes a Weyl group element from a
Weyl group character. The orthogonality and degree formulas of
Deligne and Lusztig \cite[Theorems~6.8 and~7.1]{DL} give
\begin{equation}\label{eq:orth}
 \langle R_\psi,R_{\psi'}\rangle_\Gamma=\delta_{\psi,\psi'},
 \qquad
 R_w(1)=\det_V(w)
 \frac{\prod_{d\in\mathcal D}(q^d-1)}{\det(q\,\id_V-w)},
 \quad
 \mathcal D=\{2,8,12,14,18,20,24,30\}.
\end{equation}
Here the inner product of \(R_w,R_{w'}\) is the number of elements
conjugating \(w\) to \(w'\), giving the first identity. In the
second, the denominator is the order of the torus of type \(w\)
and the numerator without the sign is the prime-to-\(p\) part of
\(|\Gamma|\). These are the usual order formulas in type \(E_8\)
\cite{GM}. The split Frobenius in these formulas includes \(q=2\).
The case of a split torus with trivial group of rational
points is included in the proofs of \cite[Theorems~6.8--7.1]{DL}.

For a unipotent label \(\eta\), the generic degree is the polynomial
in the field size giving \(\eta(1)\). We denote its lowest and
highest exponents by \(a_\eta,A_\eta\), respectively. The
coefficients \(c_{\psi\eta}\) are independent of the field size
under the unipotent parametrization, and the generic degree is
obtained by summing \(c_{\psi\eta}R_\psi(1)\) over \(\psi\)
\cite[Theorem~4.23]{Lusztig}, \cite[\S3.3.23]{DMR}.
Let \(E\) denote the permutation of the unipotent labels underlying
the signed Ennola operation of \cite[Theorem~3.3]{BMM}, in the
convention of \cite[Conjecture~3.3.26]{DMR}.
In our split type \(w_0=-1\), so this operation returns
to the same type. The degree polynomial for \(E(\eta)\)
is obtained by negating the variable and correcting the
overall sign. In particular \(E\) preserves \(a_\eta\)
and \(A_\eta\).

Write \(\mathcal H_u\) for the generic Hecke algebra with basis
\(\HT_w\), length-additive products and
\((\HT_{s_i}+1)(\HT_{s_i}-u)=0\). We use the split semisimple
algebra over \(K(u^{1/2})\), with irreducible characters
\(\psi_u\) deforming \(\psi\) at \(u^{1/2}=1\)
\cite[\S3.3.5]{DMR}. For a word \(b\), \(\HT_b\) is the ordered
product, with an open step \(i\) contributing \(\HT_{s_i}\) and a
closed step of type \(I\) contributing
\[
                 C_I=\sum_{w\in W_I}\HT_w .
\]
We use the following results of Digne, Michel and Rouquier
\cite[Lemma~3.2.6, Corollary~3.3.8 and Proposition~3.3.27]{DMR}.
For open words and for the closed galleries above one has
\begin{equation}\label{eq:euler}
 P_\eta(b;-1,t)=\sum_{\psi\in\Irr W}c_{\psi\eta}\psi_t(\HT_b).
\end{equation}
For a product of closed steps the full polynomial is
\begin{equation}\label{eq:closed}
 P_\eta(b;h,t)=\sum_{\psi\in\Irr W}c_{\psi\eta}\psi_{h^2t}(\HT_b),
\end{equation}
where the square root of the Hecke parameter is specialized
as \(u^{1/2}\mapsto -h\,t^{1/2}\).
Indeed a product of closed steps is smooth and proper, as
explained below. Each copy of degree \(j\) in
\eqref{eq:euler} contributes \((-1)^j t^{j/2}\), so
sending \(t^{1/2}\) there to \(-h\,t^{1/2}\) recovers
\(h^jt^{j/2}\). This fixes the branch even when a character
takes values outside \(K(u)\).
For \(\pi=\Delta^2\) and \(b\) an ordinary positive word,
the two translation identities at \(h=-1\) are
\begin{align}
 P_\eta(\pi b;-1,t)
   &=t^{2N-a_\eta-A_\eta}P_\eta(b;-1,t),\label{eq:fulleuler}\\
 P_\eta(\Delta b;-1,t)
   &=(-1)^{2N-A_\eta}t^{N-(a_\eta+A_\eta)/2}
                       P_{E(\eta)}(b;-1,t).\label{eq:halfeuler}
\end{align}
The question is whether one may replace \(-1\) by \(h\) in
\eqref{eq:halfeuler}, including in the base of the power
\(2N-A_\eta\).

\subsection{Flag correspondences}
Use \(G\)-equivariant complexes of \(K\)-sheaves on \(\cB^2\).
For the projections \(p_{ab}:\cB^3\to\cB^2\) define
\[
      MM'=Rp_{13!}(p_{12}^*M\otimes p_{23}^*M').
\]
We use unshifted convolution. The unit \(\one\) is the
constant sheaf on the diagonal extended by zero.
Write \(B_I\) for the analogous constant kernel on
\(\cB\times_{\cP_I}\cB\), and \(B_i=B_{\{i\}}\).
For the graph \(\gamma(B)=(B,F(B))\), define
\[
  U_\eta(M)^j=\Hom_\Gamma
          \bigl(\eta,H^j(\cB,\gamma^*M)\bigr).
\]
Here equivariance is restricted to \(\Gamma\), for which
\(\gamma\) is equivariant.
By proper base change, a product of the \(B_I\) gives exactly
the corresponding closed gallery. This is the graph description
of Deligne--Lusztig induction \cite[Propositions~2.3 and~3.1]{BDR}
with the shifts omitted. The varieties of these closed galleries
are smooth and projective. In fact, before imposing the graph
condition, projection of the chain to the last flag is a tower of
smooth flag bundles. At a point of the graph condition, its
differential is surjective and the differential of \(F\) is zero.
This gives transversality. Projectivity follows from the closed
incidence conditions.

Here are the conventions on equivariant maps used below. We
forget Weil structures when comparing maps of graded vector spaces.
An arrow of degree \(d\) is a map \(M\to N[d]\) and induces
\(U_\eta(M)^j\to U_\eta(N)^{j+d}\).
Write \(\sh{d}\) for a shift raising the grading by \(d\), so
\(M\sh{d}=M[-d]\) for even \(d\). An odd regrading will only be
a formal change of the labels on graded spaces. We use the even
maps between the unshifted kernels and their products.
The interchange of such maps has no signs.

We recall the equivariant projective bundle and Gysin formulas
in precisely the form needed here. The ring
\(R=\End^\bullet(\one)\) is the equivariant cohomology of a
flag, hence the polynomial ring on the character space of a
maximal torus in degree two. Indeed the stabilizer of a flag
is a Borel subgroup, whose unipotent radical contributes no
cohomology. We identify this character space with \(V\).
Write \(L_\lambda,R_\lambda\) for first Chern classes at the two
ends of a kernel, choosing the line bundle convention for which
\(\lambda\) has degree \((\lambda,\alpha_i)\) on an \(i\)-panel.
On \(B_i\), classes perpendicular to \(\alpha_i\) agree at the
two ends since they descend to \(\cP_{\{i\}}\).
Set \(x_i=\alpha_i/2\). The equivariant cohomology of a panel
over a fixed end is free on \(1,x_i\) at the varying end,
by the projective bundle formula. Convolution on the left
by \(B_i\) pulls back after proper direct image along the
projection forgetting the first \(i\)-position. Its right
adjoint is convolution by \(B_i[2]\) after forgetting Tate
twists, by smooth duality for this projective line bundle.
These equivariant formulas follow as well by applying the
ordinary formulas on the spaces in the action nerve
\cite{BL,BY}.

Let \(m_i:B_i\to\one\) be restriction and
\(\eta_i:\one\to B_i[2]\) the diagonal Gysin map, suppressing
its Tate twist. Then
\begin{equation}\label{eq:gysin}
 m_i\eta_i=\alpha_i,\qquad \eta_i m_i=L_{x_i}+R_{x_i}.
\end{equation}
Indeed the normal line to the diagonal in the panel correspondence
is the relative tangent line, with first Chern class \(\alpha_i\).
The diagonal class has coefficient one on \(x_i\) at the varying
end. Its restriction to the diagonal is \(2x_i\), which gives
the other coefficient by the free basis above. The projection
formula gives the second equality. On the Frobenius graph,
\begin{equation}\label{eq:F}
                  U_\eta(R_\lambda)=q\,U_\eta(L_\lambda)
\end{equation}
because pullback by \(F\) raises the corresponding split line
bundle to its \(q\)-th tensor power.

\section{The signed reflection character}\label{sec:label}

We identify the required character using the central full twist.
This also determines the coefficient of every closed gallery that
enters the proof.

\begin{lemma}\label{lem:ratio}
Among the irreducible representations \(\psi\) of \(W\), the
character \(\chi=\det_V\ot V\) is the unique one for which
\[
         \frac{\dim\psi^{s_i}}{\dim\psi}=\frac18 .
\]
Here \(\psi^{s_i}\) denotes the fixed subspace for a simple
reflection, and the ratio is independent of \(i\).
\end{lemma}
\begin{proof}
All the simple reflections are conjugate, by the odd braid
relations along the connected tree. In \(\chi\) the fixed
space of \(s_i\) is the line of \(\alpha_i\), and the reflection
representation is irreducible since the root system is irreducible.

In a representation with the stated ratio put \(p_i=(1+s_i)/2\)
and \(V_i=\im p_i\). Their sum is invariant since \(s_i=2p_i-1\),
and hence is the whole space. It is direct by the dimension
assumption. For distinct nonneighbours \(p_i p_j=0\) since these
projectors commute and their images have zero intersection.
For neighbours the restriction to \(\langle s_i,s_j\rangle\simeq S_3\)
has no trivial summand, by the same intersection condition.
On the sign and the two-dimensional standard representations
one has \(p_i p_j p_i=p_i/4\). This follows in the standard
representation by projecting to two lines meeting at angle
\(\pi/3\). Thus \(2p_j:V_i\to V_j\) is an isomorphism with inverse
\(2p_i\). Choose a basis at vertex \(1\) and transport it along
the tree by these isomorphisms. Each individual basis vector and
its seven transports span an invariant subspace. Its matrices
are those of \(\chi\) in the basis
\((-1)^{d_i}\alpha_i\), where \(d_i\) is distance from vertex \(1\).
Irreducibility gives the assertion.
\end{proof}

\begin{proposition}\label{prop:label}
The almost character \(R_\chi\) is an irreducible unipotent
character \(\rho\). It satisfies
\[
             E(\rho)=\rho,\qquad A_\rho=119,\qquad a_\rho=91 .
\]
\end{proposition}
\begin{proof}
Let \(r=\dim\psi\), \(e=\dim\psi^{s_i}\).
The eigenvalues of \(\HT_{s_i}\) in the deformation of \(\psi\)
are \(u,-1\) with multiplicities \(e,r-e\), by specialization.
The full twist is central and has length \(2N\).
The \(r\)-th power of its scalar is \(u^{2Ne}\), by determinants.
At \(u^{1/2}=1\) the scalar is one, so it is \(u^{2Ne/r}\).
This calculation may be made after adjoining fractional powers
of \(u\).

Apply \eqref{eq:euler} and \eqref{eq:fulleuler} at \(b=w\)
for every \(w\in W\). The characters of the generic Hecke
algebra are independent on the basis \(\HT_w\).
Consequently
\begin{equation}\label{eq:ratio}
        c_{\psi\eta}\ne0
        \quad\Longrightarrow\quad
        2N-a_\eta-A_\eta=2Ne/r .
\end{equation}
For each \(\eta\) occurring in \(R_\chi\), this exponent is
\(30\). Lemma~\ref{lem:ratio} shows that \(c_{\psi\eta}=0\)
for all other \(\psi\). The closed panel formula
\eqref{eq:closed} now gives \(c_{\chi\eta}(1+h^2t)\).
Its constant term is a positive integer, since it is a
multiplicity and the coefficient is nonzero.
The norm in \eqref{eq:orth} is one, so there is exactly
one such \(\eta\), with coefficient one. This proves
\(R_\chi=\rho\) and \(a_\rho+A_\rho=210\).

For a variable \(u\) the degree polynomial of \(\rho\) is
\[
   \frac1{|W|}\sum_{w\in W}\Tr(w\mid V)
         \frac{\prod_{d\in\mathcal D}(u^d-1)}{\det(u\,\id_V-w)}
\]
by \eqref{eq:orth}. At infinity the fraction is
\(u^{120}(1+u^{-1}\Tr(w\mid V)+O(u^{-2}))\).
The average of the traces is zero and the average of their
squares is one, by irreducibility and self-duality.
Thus \(A_\rho=119\) and \(a_\rho=91\).
Since Ennola preserves the extremal exponents,
\(a_{E(\rho)}+A_{E(\rho)}=210\).
Some \(c_{\psi,E(\rho)}\) is nonzero, because \(E(\rho)\)
is unipotent and the \(R_w\) are linear combinations
of the \(R_\psi\) by ordinary character inversion.
Equation~\eqref{eq:ratio} and Lemma~\ref{lem:ratio}
force \(\psi=\chi\). As \(R_\chi=\rho\), this proves
\(E(\rho)=\rho\) without using a half-twist identity.
\end{proof}

Put \(U=U_\rho\). For a finite graded space \(M\) let
\(\operatorname{Hilb}(M)=\sum_j\dim M^j\,z^j\).
The next observation allows us to work in a small quotient.

\begin{lemma}\label{lem:kill}
For any distinct \(i,j\) and any products \(A,C\) of closed
panel kernels one has \(U(A B_{\{i,j\}} C)=0\).
The nonzero values on the empty word, a single panel and
a product along a simple path in the tree are given by
\[
 \operatorname{Hilb}U(\one)=8,\qquad
 \operatorname{Hilb}U(B_i)=1+z^2,\qquad
 \operatorname{Hilb}U(B_i B_j)=z^2\quad(i\sim j).
\]
\end{lemma}
\begin{proof}
In the generic Hecke algebra put \(S_i=1+\HT_{s_i}\).
The parabolic sum \(C_I\) divided by
\(\sum_{w\in W_I}u^{\ell(w)}\) is the projector to the
trivial representation of that parabolic. Indeed multiplication
by any of its simple generators acts on the sum by \(u\),
as is seen by pairing the elements of \(W_I\) along that
generator. Its rank in the deformation of \(\chi\) equals the
rank at \(u=1\), because its trace is a constant integer.
For two distinct vertices this rank is zero, as the two
simple fixed lines are distinct. Now use \eqref{eq:closed}
with Proposition~\ref{prop:label}. The operator \(S_i\) has
rank one and trace \(1+u\). For neighbours, expansion gives
\(S_iS_jS_i=C_{\{i,j\}}+u S_i\), whence
\(\Tr(S_i S_j)=u\) by taking traces and using
\(S_i^2=(1+u)S_i\). A simple path with at least three
vertices has nonadjacent endpoints. Cyclically permuting
the trace puts the two endpoint factors together, giving
zero because their product is \(C_{\{i,j\}}\) for those
endpoints. This gives the claimed list.
\end{proof}

\begin{example}\label{ex:one}
The variety for one closed step is
a disjoint union of projective lines indexed by
\(\cP_{\{i\}}^F\). Its degree-zero cohomology in the
\(\rho\)-multiplicity space is a line and multiplication
by \(L_{x_i}\) carries this line isomorphically to degree two.
Restriction of constants from each projective line to its
rational points is injective. Removing these points gives
\[
                     P_\rho(i;h,t)=7h+h^2t .
\]
This also fixes the convention that the open step is obtained
by restriction from the closed step to the diagonal in a
two-term resolution.
\end{example}

\section{The action on a column of flag correspondences}\label{sec:column}

We give a construction using just the rank-one and rank-two
flag bundles. It is the part of the small-cell construction
\cite{KMMZ} needed to follow the restriction maps.
All assertions about maps in this section concern the geometric
category, with Weil structures forgotten.

\subsection{Reduction to paths}
Let \(\cA\) be the graded additive category of products of
the \(B_i\), including \(\one\), sums and grading shifts, with
the equivariant maps of Section~\ref{sec:pre}.
Form the quotient \(\overline{\cA}\) by the maps that factor
through sums of shifts of \(A B_{\{i,j\}} C\), \(i\ne j\).
Equivalently, first include these objects and then set
their identities to zero. Further convolution enlarges one of the two contexts,
so these maps form a two-sided tensor ideal.
Lemma~\ref{lem:kill} implies that \(U\) factors through the
quotient. When making formal shifts we keep the underlying
maps, reindexing a degree \(d\) map \(M\to M'\) to degree
\(d+b-a\) from \(M\sh a\) to \(M'\sh b\).
The notation \(\sh a\) on its own always denotes an internal
shift, and cochain shifts of a complex of such objects will be
written with square brackets.

Set \(p_i=B_i\sh{-1}\). These panels are self-adjoint by the
adjunction in Section~\ref{sec:pre}. The unit and counit
identities descend to the quotient. If \(i,j\) are vertices,
let \(p_{ij}\) denote the ordered product along the unique
simple path from \(i\) to \(j\), with endpoints included.
In particular \(p_{ii}=p_i\).
\begin{lemma}\label{lem:path}
In \(\overline{\cA}\) every nonempty product of panels is
a direct sum of shifts of paths, possibly zero. In fact
\begin{equation}\label{eq:path}
 p_{ij}p_{kl}\simeq
 \begin{cases}
 p_{il}\sh{-1}\oplus p_{il}\sh1,&j=k,\\
 p_{il},& j\sim k,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
By the projective bundle formula \(B_i B_i\simeq B_i\oplus
B_i\sh2\), with the two summands given by \(1,x_i\)
at the intermediate flag. For nonadjacent distinct vertices
\(B_i B_j=B_{\{i,j\}}\), since the two positions vary
independently. For neighbours one has
\begin{equation}\label{eq:A2}
 B_i B_j B_i\simeq B_{\{i,j\}}\oplus B_i\sh2 .
\end{equation}
Indeed the forgetful map to the two endpoint flags is a
proper birational map of smooth varieties of equal dimension.
In a fibre of type \(A_2\), take the \(i\)-step to vary the
line and the \(j\)-step to vary the plane. If the endpoint
planes differ, the intermediate line is their intersection.
If they agree, the intermediate line ranges over a projective
line. The second locus on the target is the \(i\)-panel
correspondence. The pullback of the constant kernel is split
off by proper trace, since the composite has degree one over
the open locus. The complement is supported on the second
locus with only one cohomology sheaf, the constant top
cohomology of this projective line bundle, giving
\eqref{eq:A2}. The maps and the splitting are equivariant.
In the opposite convention one exchanges lines and planes.

Thus \(p_i p_i\simeq p_i\sh{-1}\oplus p_i\sh1\) and
\(p_i p_j p_i\simeq p_i\) for neighbours. After deleting
repetitions, every remaining nonzero word is a walk, and
deleting immediate retracings in a tree leaves the unique
simple path. This proves the lemma.
\end{proof}

\subsection{The column and its arrows}
Fix \(o=1\) and write \(X_i=p_{io}\).
Use the full subcategory on their sums and shifts, then
specialize the polynomial action at the right endpoint to
the origin. This means quotienting each graded Hom space
by its multiples of \(R_{>0}\) acting on the right.
Call the resulting category \(\cM\).
Left convolution descends, since it preserves the exterior
right endpoint. Formula~\eqref{eq:path} shows that it
preserves the column.

Let \(Z\) be the zigzag algebra of the numbered tree over \(K\).
It has idempotents \(e_i\), arrows \(a_{ij}\) for \(i\sim j\)
and loops \(z_i\) at the vertices, in degrees \(0,1,2\),
respectively. We multiply paths in traversal order.
The only nonzero products of positive-degree basis paths are
\(a_{ij}a_{ji}=z_i\). Write \(Q_i=Ze_i\).
A path in \(e_iZe_j\) acts by right multiplication
\(Q_i\to Q_j\). Put \(\sigma_i=(-1)^{d_i}\) for the distances
of Lemma~\ref{lem:ratio}.

\begin{proposition}\label{prop:column}
The graded category \(\cM\) identifies with the sums and
shifts of the \(Q_i\), by \(X_i\mapsto Q_i\).
The left action of a linear form \(\lambda\) on \(X_i\)
is right multiplication by
\(\sigma_i(\lambda,\alpha_i)z_i\).
\end{proposition}
\begin{proof}
Before specialization, the successive adjunctions identify
\[
        \Hom^\bullet(X_i,X_j)=
                \Hom^\bullet(\one,p_{oi}p_{jo}).
\]
They preserve the right polynomial action.
Before passage to the quotient,
\(\Hom^\bullet(\one,p_o)\) is freely generated over \(R\)
by \(\eta_o\) of degree one, by purity of the diagonal in
the panel. Its image in the quotient is a nonzero cyclic
quotient. Indeed \(m_o\) survives by Example~\ref{ex:one},
and its adjoint belongs to this Hom space in degree one.
A nonzero homogeneous cyclic quotient retains its generating
line on specialization. It follows from \eqref{eq:path}
that the graded Hom spaces in \(\cM\) have Hilbert series
\[
 \operatorname{Hilb}\Hom^\bullet_{\cM}(X_i,X_j)=
 \begin{cases}
  1+z^2,&i=j,\\
  z,&i\sim j,\\
  0,&\text{otherwise}.
 \end{cases}
\]

Let \(h_i\) be the left action of \(x_i\) on \(X_i\).
For an endomorphism the adjunction above places the left
polynomial at the middle flag of the consecutive \(i,i\)
in \(p_{oi}p_{io}\). Splitting this pair using \(1,x_i\)
gives the degree-zero and degree-two lines, respectively,
after the other retracings are removed. To see that the
second line is obtained from the first by \(x_i\), the
degree-zero identity maps into the first copy by grading.
The map from this copy to the second given by multiplication
by the middle \(x_i\) is the identity of the underlying
single panel. It stays the identity after tensoring the
surrounding paths and reducing them. Hence \(h_i\ne0\).
The component of \(\lambda\) perpendicular to \(\alpha_i\)
passes through the middle panel and has zero coefficient
on the \(x_i\) copy. The degree-two part of the first copy
after specialization is zero. This proves that
\(L_\lambda=(\lambda,\alpha_i)h_i\) on \(X_i\).

Denote left convolution by \(p_j\) by \(\theta_j\).
For \(i\sim j\) we have \(\theta_j X_i\simeq X_j\).
The insertion and restriction of the \(j\)-panel give two
opposite arrows of degree one between \(X_i\) and \(X_j\).
Their composites, in order on \(X_i\) and \(X_j\), are
\(-h_i\) and \(h_j\) by \eqref{eq:gysin}.
For the second composite we used \(\theta_j(h_i)=0\).
Indeed a form \(\lambda\) satisfying
\((\lambda,\alpha_j)=0\) and \((\lambda,\alpha_i)=1\) passes through the \(j\)-panel and acts by
zero on \(X_j\). Choose \(z_i=\sigma_i h_i\). Multiplying
one of the two arrows on this edge by \(\sigma_j\)
makes both retracings the prescribed \(z_i,z_j\).
All other positive-degree products vanish by the Hom
dimensions, proving the proposition.
\end{proof}

\subsection{The bimodules and the restriction map}
Every \(K\)-linear additive graded endofunctor of the column
commuting with shifts is represented on its projectives by
tensoring with a graded \(Z\)-bimodule.
Explicitly, take its value on the left regular module
\(\bigoplus_i Q_i=Z\), with right action induced by the
endomorphisms given by right multiplication. The identification
on \(Z\) extends to its summands and their shifts. A homogeneous
natural transformation compatible with shifts is recovered
by evaluation on \(Z\).
Thus the action gives a monoidal functor \(\mathcal R\) from
\(\overline{\cA}\) to graded bimodules. Put
\[
            P_{ij}=Ze_i\ot_K e_jZ,\qquad P_i=P_{ii}.
\]

\begin{lemma}\label{lem:act}
There are identifications
\[
 \mathcal R(\one)=Z,\quad
 \mathcal R(B_i)=P_i,\quad
 \mathcal R(p_{ij})=P_{ij}\sh{-1}
\]
under which \(\mathcal R(m_i)\) is multiplication \(P_i\to Z\).
\end{lemma}
\begin{proof}
Since \(X_i\) begins with \(p_i\), the \(1\) summand of the
doubled panel gives an inclusion
\(l_i:X_i\to p_i X_i\) of degree \(-1\) with
\(m_i l_i=1\). For \(Y\in\cM\) define
\[
 Q_i\ot_K\Hom^\bullet_{\cM}(X_i,Y)\sh{-1}
                  \longrightarrow \theta_i Y
       \quad\text{by}\quad f\longmapsto\theta_i(f)l_i
\]
on the copies of \(Q_i\). This is natural in \(Y\).
For \(Y=X_i\) the two maps for \(1,h_i\) are precisely the
two inclusions given by \(1,x_i\) at the middle flag.
If \(Y=X_j\) with \(j\sim i\), choose \(p_iY\simeq X_i\)
and take \(f\) to be the restriction \(p_iY\to Y\).
The lower inclusion of \(p_iY\) into \(p_i p_iY\)
identifies with \(l_i\), since both have degree \(-1\)
and compose with restriction of the first step to the identity.
Uniqueness follows from the two summands of the doubled
panel and the endomorphism degrees of \(X_i\). Restricting the second step on the same
inclusion also gives the identity, since the middle class
is \(1\). Thus the displayed comparison is an isomorphism.
At all other vertices both sides vanish.
Under this comparison restriction sends each copy indexed by
\(f\) to \(f\), which is bimodule multiplication. This
proves the formula for \(B_i\).
Finally \(e_i Z e_j\) is a line of degree one for neighbours,
so tensoring along a simple path gives the formula for
\(p_{ij}\).
\end{proof}

\section{The multiplicity complex of an open word}\label{sec:trace}

\subsection{The twisted quotient}
Let \(v\in K^\times\) have infinite multiplicative order.
On \(Z\) let \(D_v(a)=v^{|a|}a\) for homogeneous \(a\).
For a graded \(Z\)-bimodule \(M\) define
\begin{equation}\label{eq:K}
 K_v(M)=M/\operatorname{span}_K\{ax-xD_v(a):a\in Z,\ x\in M\}.
\end{equation}
This is the degree-zero Hochschild quotient with a grading
automorphism, as in \cite{BPW,Lip}. The internal grading
introduces no signs. On complexes we apply \(K_v\) term by term.
The relation with \(x=1\) in \(Z\) kills all paths of positive
degree, and the degree-zero algebra is commutative. Thus
\(K_v(Z)=\bigoplus_i K e_i\). For projective bimodules one has
\begin{equation}\label{eq:corner}
 K_v(P_{ij})\longrightarrow e_j Z e_i,\qquad
 [a\ot b]\longmapsto D_v^{-1}(b)a.
\end{equation}
The inverse sends \(x\) to \([x\ot e_j]\).
Indeed move \(b\) to the left using \eqref{eq:K}, then apply
the idempotent \(e_j\). In particular, a bimodule entry
\(a\ot b\mapsto a p\ot r b\) acts on this corner by
\begin{equation}\label{eq:entry}
                   x\longmapsto v^{-|r|} r x p .
\end{equation}

\begin{theorem}\label{thm:maps}
If \(v^2=q^{-1}\), the functors \(U\) and \(K_v\mathcal R\)
are naturally isomorphic on the additive category of products
of closed panels, including their homogeneous maps.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:path}, we can compare the functors on the
unit and the simple paths with their shifts. For a path on
\(m\) vertices from \(i\) to \(j\), its unshifted kernel
acts by \(P_{ij}\sh{m-1}\) by Lemma~\ref{lem:act}.
Thus \eqref{eq:corner} gives exactly the dimensions of
Lemma~\ref{lem:kill}. Both functors have nonzero values only
at the unit, at \(B_i\), and at \(B_i B_j\) for \(i\sim j\),
up to regrading. We must compare the maps.

On either functor the endpoint relation is
\(R_\lambda=q L_\lambda\). This is \eqref{eq:F} for \(U\).
For \(K_v\mathcal R\), the two actions are multiplication
by \(c_\lambda=\sum_i\sigma_i(\lambda,\alpha_i)z_i\)
on the respective sides, by Proposition~\ref{prop:column}.
Indeed in \(MY\) the right endpoint of the acting kernel
\(M\) is the left endpoint of the column object \(Y\).
Only the other endpoint of \(Y\) was specialized to zero.
Thus the action at the intermediate flag is right
multiplication by \(c_\lambda\) on \(\mathcal R(M)\).
Equation~\eqref{eq:K}
therefore gives \(L_\lambda=v^2 R_\lambda\), as desired.

For either functor take a basis \(u_i\) of the bottom line
of \(B_i\) and put \(w_i=L_{x_i}u_i\) in degree two.
This is a basis by Example~\ref{ex:one} for \(U\), and by
the nonzero loop on \(Q_i\) for \(K_v\mathcal R\).
For \(\lambda\) perpendicular to \(\alpha_i\), the endpoint
operators on \(B_i\) are equal, hence zero since \(q\ne1\).
It follows that
\[
 L_\lambda u_i=(\lambda,\alpha_i)w_i,\qquad
 R_\lambda u_i=q(\lambda,\alpha_i)w_i.
\]
Write \(b_i=m_i u_i\) in the value at \(\one\), and define
\(c_{ji}\) by \(\eta_j b_i=c_{ji}w_j\), writing the same
symbols for the evaluated maps. From \eqref{eq:gysin} we get
\(c_{ii}=1+q\).

For distinct \(i,j\) consider the composite
\[
 \begin{array}{ccccc}
 K u_i\oplus K u_j
 &\xrightarrow{\ (B_i\eta_j,\,\eta_i B_j)\ }&
 \text{degree two at }B_iB_j
 &\xrightarrow{\ (B_i m_j,\,m_i B_j)^{\rm t}\ }&
 K w_i\oplus K w_j .
 \end{array}
\]
On the diagonal we use \(m_j\eta_j=\alpha_j\) and
\(m_i\eta_i=\alpha_i\) at the appropriate endpoints.
Off the diagonal, operations in the two different factors
commute. Its matrix is
\[
          \begin{pmatrix}
          q(\alpha_j,\alpha_i)&c_{ij}\\
          c_{ji}&(\alpha_i,\alpha_j)
          \end{pmatrix}.
\]
For nonneighbours it is zero. For neighbours the middle space
is a line and a diagonal entry is nonzero. The determinant
therefore gives \(c_{ij}c_{ji}=q\).
Choose a square root of \(q\) and rescale \(u_i,w_i\) together
along the tree so that all adjacent coefficients are \(\sqrt q\).
Let \(A\) be the adjacency matrix of the tree. Then
\begin{equation}\label{eq:panelmatrix}
                        (c_{ij})=(1+q)I+\sqrt q\,A .
\end{equation}
To prove invertibility, observe that the positive definiteness of
\(2I-A\) and bipartiteness give \(\operatorname{Spec}(A)\subset
(-2,2)\), whereas \(\sqrt q+1/\sqrt q>2\) for the positive
real choice of the root. The statement holds over \(K\)
by the same algebraic identity. Applying the \(\eta_j\)
now proves that the eight \(b_i\) are independent. They form
a basis at the unit.

We can therefore identify the two functors by the three
lists of vectors \(b_i,u_i,w_i\). They agree on the two
endpoint actions, the \(m_i\), and the \(\eta_i\).
These suffice for all maps between the unit and single
panels. Indeed maps to and from the unit are generated over
\(R\) by restriction and the Gysin map, respectively.
For \(B_i\) the endomorphisms in degree zero are scalars,
and those in degree two are generated by the endpoint classes
by the projective bundle formula. For \(i\ne j\), restrict
\(B_i\) to the support of \(B_j\) by adjunction for the closed
embedding. The restriction is the constant diagonal kernel,
since the two correspondences meet just on the diagonal.
Purity in codimension one gives first possible degree two,
with generator \(\eta_j m_i\). Higher degrees act by zero
on the indicated graded spaces.

For \(i\sim j\) the composite of \(B_i\eta_j\) followed by
\(B_i m_j\) on the bottom line is \(-q\) in the chosen bases.
We identify the value at \(B_i B_j\) using the surjection
\(B_i\eta_j\). This also matches the injection \(B_i m_j\).
Precomposing with this surjection at the source, or
postcomposing with the injection at the target, reduces
every other comparison involving an adjacent pair to a map
between single panels or the unit. This proves naturality
on the paths. Extending by sums and shifts gives the result
on every product, since two decompositions are related
by a matrix of the very maps just compared.
\end{proof}

\subsection{Imposing the open conditions}
Define the complex of graded bimodules
\[
     T_i=[P_i\xrightarrow{\ \mu_i\ }Z]\quad
          \text{in positions }-1,0,\qquad
               \mu_i(a\ot b)=ab .
\]
For \(b=i_1\cdots i_n\) put
\(T_b=T_{i_1}\ot_Z\cdots\ot_Z T_{i_n}\), using the ordinary
cochain tensor signs. The term of \(T_b\) in position \(-s\)
selects \(s\) letters to carry \(P_i\), with all others carrying
the regular bimodule \(Z\).
For a scalar \(u\) of infinite multiplicative order set
\begin{equation}\label{eq:Fb}
 {\mathcal P}_u(b)=
       \sum_{a,j}h^{n+a+j}t^{j/2}
                  \dim H^a(K_v(T_b))_j,\qquad v^{-2}=u .
\end{equation}
The subscript \(j\) denotes internal degree.
Changing \(v\) to \(-v\) changes \(D_v\) by conjugation by
\(\sum_i\sigma_i e_i\), hence has no effect. More generally,
replacing \(D\) by \(g D(-)g^{-1}\) in \eqref{eq:K} induces
an isomorphism to the original quotient by right multiplication
by \(g\), for a degree-zero unit \(g\).

\begin{proposition}\label{prop:cube}
For every ordinary positive word \(b\) in type \(E_8\),
\[
                       P_\rho(b;h,t)={\mathcal P}_q(b).
\]
\end{proposition}
\begin{proof}
For each panel the resolution of the extension by zero from
its open orbit is \([B_i\xrightarrow{m_i}\one]\) in positions
\(0,1\). This is the localization triangle for its diagonal.
On the proper closed gallery take the tensor product of these
resolutions pulled back at the respective steps. Its restriction
to the open locus is the constant sheaf in degree zero.
At any point outside that locus a factor is contractible,
so the product resolves the extension by zero.
Filter its compactly supported cohomology by the resolution
degree and take the \(\rho\)-multiplicity. The first page
in bidegree \((p,j)\) is the sum of \(U^j\) on products
with \(p\) diagonal positions. The first differential is the
alternating sum of the corresponding restrictions. Every
summand is pure of weight \(j\), by the smoothness and
properness proved in Section~\ref{sec:pre}. All differentials
after the first change \(j\) and hence vanish. For a fixed
total degree the distinct rows have distinct weights,
so the second page gives the weight multiplicities.

By Theorem~\ref{thm:maps} and Lemma~\ref{lem:act}, the
complex in that row is the internal degree \(j\) part of
\(K_v(T_b)\), with \(a=p-n\). More explicitly, for a
subset \(S\) of panel positions the change from the signs
counting earlier diagonal positions to the signs counting
earlier panel positions is conjugation by
\((-1)^{\sum_{i\in S}(i-1)}\). Thus the total degree is
\(a+n+j\) as in \eqref{eq:Fb}.
\end{proof}

\begin{example}
For adjacent vertices \(i,j\), the closed products in the
two-step resolution give a degree-zero row
\(K^2\to K^8\) in positions \(1,2\), of rank two by
\eqref{eq:panelmatrix}. The degree-two row is
\(K\to K^2\) in positions \(0,1\), of rank one by the
adjacent-pair calculation. Consequently
\(P_\rho(ij;h,t)=6h^2+h^3t\).
\end{example}

\section{The effect of the half twist}\label{sec:delta}

We compute the action on the bimodules before taking the
cyclic quotient. For a bimodule \(M\) and an automorphism
\(\varphi\) of \(Z\), a subscript \(\varphi\) on the right
or on the left means precomposition of that action with
\(\varphi\). Cochain shifts satisfy \(C[k]^a=C^{a+k}\).

\subsection{Alternating blocks}
Let \(I_0,I_1\) be the two colours of the tree, with vertex \(1\)
in \(I_0\), and let \(c\) be the product of the reflections
of \(I_0\) followed by those of \(I_1\).
We use the same letter for its positive lift.

\begin{lemma}\label{lem:coxword}
The word \(c^{15}\) represents \(\Delta\).
The adjacency matrix \(A\) has eigenvalues
\(2\cos(m\pi/30)\), \(1\le m<30\), \(\gcd(m,30)=1\).
\end{lemma}
\begin{proof}
The path determinants \(D_j=\det(XI-A_{\mathrm{path},j})\)
satisfy \(D_0=1,\ D_1=X,\ D_{j+1}=X D_j-D_{j-1}\).
Expanding at the trivalent vertex gives
\begin{align*}
 f(X)=\det(XI-A)
   &=X D_1D_2D_4-D_0D_2D_4-D_1D_1D_4-D_1D_2D_3\\
   &=X^8-7X^6+14X^4-8X^2+1 .
\end{align*}
Expansion gives \(z^8 f(z+z^{-1})=\Phi_{60}(z)\), the
sixtieth cyclotomic polynomial, proving the spectrum assertion.
In the simple-root basis with the colours separated, write
\(A=\left(\begin{smallmatrix}0&C\\ C^{\rm t}&0\end{smallmatrix}\right)\).
The two blocks of reflections have matrices
\[
   \begin{pmatrix}-I&C\\0&I\end{pmatrix},
   \qquad
   \begin{pmatrix}I&0\\C^{\rm t}&-I\end{pmatrix}.
\]
The real singular vectors of \(C\) decompose their product
into two-dimensional blocks of determinant one and trace
\(2\cos(2\theta)\), where \(2\cos\theta\) runs over the
positive eigenvalues of \(A\). All four numerators
\(m=1,7,11,13\) of \(\theta=m\pi/30\) are odd. Thus the
fifteenth power is \(-I\). It reverses all \(120\) positive
roots and the word has length \(120\), proving reducedness.
\end{proof}

We use \(c^{15}=(14682357)^{15}\) as the expression for
\(\Delta\) in \(T_\Delta\) below.

\begin{proposition}\label{prop:long}
For \(\iota^2=-1\) there is an isomorphism in the derived
category of graded \(Z\)-bimodules
\begin{equation}\label{eq:long}
                  T_\Delta\simeq Z_{D_\iota}\sh{30}[29].
\end{equation}
\end{proposition}
\begin{proof}
The symmetric form on \(Z\) used here is
\((a,b)\mapsto\operatorname{tr}(ab)\), where
\(\operatorname{tr}\) takes value one on the \(z_i\)
and zero on all other basis paths. The dual path \(p^\vee\)
of \(p\) exchanges \(e_i,z_i\) and reverses an arrow. Set
\[
 \kappa_i:Z\to P_i,\qquad
       \kappa_i(1)=\sum_{p\text{ ending at }i}p\ot p^\vee .
\]
It is a bimodule map of degree two. Indeed the displayed
tensor is the component of the dual-basis tensor with
middle idempotent \(e_i\). By invariance of the pairing,
multiplying on either exterior side gives the same result.

We recall the elementary inverse from the zigzag braid action
\cite{HK,LQ}. The inverse to \(T_i\) up to homotopy is
\([Z\xrightarrow{\kappa_i}P_i\sh{-2}]\) in positions \(0,1\).
In either tensor order split \(P_i\ot_Z P_i\sh{-2}\)
by the two middle paths \(e_i,z_i\). The component from
position \(-1\) to the \(z_i\) copy is an identity up to
sign, and so is the component from the \(e_i\) copy to
position \(1\), by evaluation on \(e_i\ot e_i\).
Cancelling these two isomorphisms leaves \(Z\) in degree zero.
Thus each block acts by an equivalence on the bounded homotopy
category of graded projectives.

The complex for a single colour consists of
\(\bigoplus_{i\in I_\epsilon}P_i\to Z\), since products of
distinct \(P_i\) in that colour are zero.
On \(Q_j\) of its own colour, cancellation of the \(e_j\)
copy against the target gives \(Q_j\sh2[1]\). On \(Q_j\) of the
opposite colour it gives
\[
                   [\,\bigoplus_{i\sim j}Q_i\sh1\to Q_j\,].
\]
Fix \(j\) and begin with the colour opposite to \(j\).
For successive alternating blocks put
\[
        a_{-1}=0,\quad a_0=\mathbf e_j,\quad
        a_{m+1}=A a_m-a_{m-1}
\]
in the vertex coordinate space. On the eigenvalue
\(2\cos\theta\) the multiplier taking \(a_0\) to \(a_m\)
is \(\sin((m+1)\theta)/\sin\theta\). Lemma~\ref{lem:coxword}
therefore gives \(a_{28}=\mathbf e_j,\ a_{29}=0\) and
\(a_m\ne0\) for \(0\le m\le28\). For the last assertion
take the component on the positive eigenvector for
\(2\cos(\pi/30)\), which exists by connectedness and the
Perron--Frobenius theorem.

After \(m\) blocks, \(0\le m\le29\), the two terms that
remain after cancelling isomorphisms are
\begin{equation}\label{eq:two}
 \begin{array}{c|cc}
 \text{position}&-m&1-m\\ \midrule
 \text{term}&\displaystyle\bigoplus_i(Q_i\sh m)^{a_{m,i}}&
             \displaystyle\bigoplus_i(Q_i\sh{m-1})^{a_{m-1,i}} .
 \end{array}
\end{equation}
At \(m=0\) this is \(Q_j\).
Assume the assertion for \(m\le28\).
The supports of the two vectors have opposite colours.
The next block uses the opposite-colour formula on the left
term and the same-colour formula on the right term.
Cancelling the identity components within the latter gives
in position \(-m-1\) the vector \(A a_m\) in shift \(m+1\).
In position \(-m\) there are \(a_m\) in shift \(m\)
and \(a_{m-1}\) in shift \(m+1\).
The differential to the last group is a scalar matrix at
each vertex. If any such matrix were not onto, a scalar
change of basis would split off a nonzero one-term complex.
The rest would still be nonzero in the homotopy category.
In fact the \(a_m\) copies in shift \(m\) survive reduction
modulo the positive-degree ideal of \(Z\), since all their
incoming entries have degree one in \(Z\).
This contradicts indecomposability, preserved from \(Q_j\)
by the preceding equivalences. Cancelling the surjective
scalar part now gives \eqref{eq:two} for \(m+1\).

The 29 blocks beginning with the opposite colour thus give
\(Q_j\sh{28}[28]\). Among the 30 blocks of \(\Delta\)
acting from right to left there is one more block of the
same colour as \(j\), either first or last. In both cases
\[
                         T_\Delta e_j\simeq Q_j\sh{30}[29].
\]
In particular \(T_\Delta\) has just one cohomology bimodule.
After removing the shifts, choose its left-module
identification with \(Z\) respecting the right idempotents.
The right action is given by a graded automorphism \(\varphi\)
fixing the \(e_i\), since the equivalence is fully faithful on the
homogeneous maps between the \(Q_j\). More explicitly,
the \(T_\Delta e_j\) have already been identified up to
homotopy with projectives in a common cochain position,
so passage to their cohomology is an isomorphism on these
map spaces. Truncation identifies
the original complex with this shifted cohomology in the
derived category of bimodules.

To determine \(\varphi\), left and right multiplication by
\(z_j\) for \(j\ne i\) agree on \(T_i\). For the remaining
loop, \(\kappa_i\) gives the homotopy
\[
          L(z_i)\simeq R\Bigl(-z_i-\sum_{j\sim i}z_j\Bigr).
\]
Indeed
\(\mu_i\kappa_i(1)=2z_i+\sum_{j\sim i}z_j\) and
\(\kappa_i\mu_i(e_i\ot e_i)=z_i\ot e_i+e_i\ot z_i\).
In the basis \(\sigma_j z_j\) this transport sends the
\(i\)-th basis vector to its negative plus the sum of its
neighbours, fixing the others. This is the simple reflection
on the fundamental weights, the basis dual to the simple
roots. Sliding through the word therefore acts by \(-1\), since
the reversed word represents the same longest element.
Consequently \(\varphi(z_i)=-z_i\).
If \(\varphi(a_{ij})=c_{ij}a_{ij}\), then
\(c_{ij}c_{ji}=-1\). Along the tree choose \(b_i\ne0\)
recursively so that \(c_{ij}=\iota b_i/b_j\).
The reverse equation follows automatically.
Thus \(\varphi\) differs from \(D_\iota\) by conjugation by
\(\sum_i b_i e_i\), which gives isomorphic twisted bimodules.
\end{proof}

\subsection{Passing through the quotient}
The derived isomorphism \eqref{eq:long} requires a further
argument because \(K_v\) is a quotient functor. We supply it
for the coefficients occurring here.

\begin{lemma}\label{lem:bar}
If \(v\) has infinite multiplicative order, the higher left
derived functors of \(K_v\) vanish on \(Z\) and on all projective
bimodules.
\end{lemma}
\begin{proof}
The relation in \eqref{eq:K} is equivalently
\(D_v^{-1}(a)x-xa\). Hence \(K_v\) is the ordinary Hochschild
quotient on \({}_{D_v^{-1}}M\) \cite[Proposition~2]{Lip}.
For \(M=Z\) compute the derived quotient by the free
bar resolution. Put \(\sigma=D_v^{-1}\).
The chains in dimension \(n\) are \(Z^{\otimes_K(n+1)}\).
For \(n\ge1\), the face \(d_i\) for \(i<n\) multiplies consecutive entries
\(i,i+1\), indexed from zero, and the last face is
\((\sigma(a_n)a_0,a_1,\ldots,a_{n-1})\).
Write \(b\) for the alternating boundary and \(b'\) for the
sum omitting the last face, with \(b_0=b'_0=0\). Let
\[
 t_n(a_0,\ldots,a_n)=(-1)^n(\sigma(a_n),a_0,\ldots,a_{n-1}),
 \qquad N_n=1+t_n+\cdots+t_n^n .
\]
The cyclic homotopy of \cite[\S2.1]{Loday} works before
taking coinvariants, as in the paracyclic identity
\cite[(2.19)]{KK}. Indeed \(d_0t_n=(-1)^n d_n\) and
\(d_i t_n=-t_{n-1}d_{i-1}\) for \(1\le i\le n\).
Summing first once and then over all rotations gives
\(b(1-t)=(1-t)b'\) and \(b'N=Nb\).
Prepending the unit defines \(s\) with \(b's+sb'=1\).
Thus \(B=(1-t)sN\) satisfies
\[
 bB+Bb=1-t_n^{n+1}=1-\sigma^{\otimes(n+1)} .
\]
On total internal degree \(j>0\) this is the nonzero scalar
\(1-v^{-j}\). The part of degree zero is the ordinary
Hochschild complex of \(\bigoplus_i K e_i\), which is
projective over its enveloping algebra since that algebra
is a product of fields. This proves the assertion for \(Z\).
Projective bimodules are acyclic for the derived quotient
by definition.
\end{proof}

\begin{theorem}\label{thm:sign}
For each ordinary positive word \(b\), every prime power \(q\)
and every \(r\ge0\), one has
\begin{equation}\label{eq:all}
          P_\rho(\Delta^r b;h,t)=
              h^{121r}t^{15r}\,{\mathcal P}_{(-1)^r q}(b).
\end{equation}
\end{theorem}
\begin{proof}
All terms of \(T_\Delta\ot_Z T_b\) are sums of shifts of
\(Z\) and projective bimodules. For a bounded complex of
such terms the ordinary and derived quotients agree, by
the spectral sequence obtained by resolving each term
and Lemma~\ref{lem:bar}. All terms of \(T_b\) are also
projective on the left. Thus in the derived quotient we
can replace \(T_\Delta\) by \eqref{eq:long}. The map
\[
 Z_{D_\iota}\ot_Z T_b\longrightarrow{}_{D_\iota^{-1}}T_b,
 \qquad a\ot x\longmapsto D_\iota^{-1}(a)x
\]
is a bimodule isomorphism. On the latter complex the relation
is \(D_\iota^{-1}(a)x-xD_v(a)\), giving \(K_{\iota v}\)
on \(T_b\). This identity also holds for the derived functors
since twisting is an exact autoequivalence preserving projectives.
As \(\iota v\) still has infinite order, Lemma~\ref{lem:bar}
applies again. We have proved
\[
 H^\bullet K_v(T_\Delta\ot_Z T_b)
       \simeq H^\bullet\bigl(K_{\iota v}(T_b)\sh{30}[29]\bigr).
\]
One half twist changes \(v^{-2}\) to \(-v^{-2}\).
It increases the word length by \(120\), decreases the
cochain position by \(29\), and increases the internal
degree by \(30\). In \eqref{eq:Fb} the resulting shifts
are \(120-29+30=121\) and \(30/2=15\).
Iteration and Proposition~\ref{prop:cube} prove the formula.
\end{proof}

\begin{example}
The empty word gives \(P_\rho(\Delta)=8h^{121}t^{15}\).
For two half twists \eqref{eq:all} gives
\(P_\rho(\pi b)=h^{242}t^{30}P_\rho(b)\), in agreement with
the full-twist translation. A single panel or an adjacent
pair in the open-word examples above has the same ranks at
both signs, since the only scalar needed for the adjacent
pair is \(-u\) and the analogue of \eqref{eq:panelmatrix}
is invertible for \(u=\pm q\).
\end{example}

\section{A two-term obstruction in weight ten}\label{sec:cert}

We now compute \(\mathcal P_u(\wc)\) for the word of
Theorem~\ref{thm:main}. The variable \(u=v^{-2}\) controls
the differential. The variable \(t\) in the multiplicity
polynomial still records half the weight.

\subsection{An integral recurrence}
For a basis path \(p:i\to j\) of \(Z\) define
\[
                \delta(p)=\frac{|p|+d_i-d_j}{2}.
\]
This is zero on outward arrows and idempotents and one on
inward arrows and loops. It is additive on nonzero products.
The dilation \(D_v\) differs from \(p\mapsto v^{2\delta(p)}p\)
by conjugation by \(\sum_i v^{-d_i}e_i\). For the recurrence
in this section only, use the latter dilation in \eqref{eq:K}.
On a closed path the sum of the
\(\delta\)'s is half the ordinary degree, by telescoping.
In the bases of \eqref{eq:corner} the map
\eqref{eq:entry} becomes \(x\mapsto u^{\delta(r)}r x p\).

For clarity we give a recurrence and the intermediate sizes
of the calculation. It uses only addition, multiplication,
and removal of pairs joined by an identity with coefficient
\(1\) or \(-1\). Denote the ordered basis of \(e_iZe_j\)
by \(\mathcal E(i,j)\), listing \(e_i\) before \(z_i\)
when \(i=j\). We write \(ij\) for an arrow in tables of
paths. Record a shifted copy of \(P_{ij}\) as
\((a,i,j,m)\), where \(a\) is its cochain position and
\(m\) is the degree of its generator for \(\delta\).
The corresponding ordinary internal degree is
\(2m-d_i+d_j\), by telescoping along the internal paths.
The regular term \(Z\) is always record number zero,
with data \((0,0,0,0)\). An entry \((p,r)\) is the map
\(x\ot y\mapsto xp\ot r y\). For target \(Z\), the symbol
\((p,\varnothing)\) means \(x\ot y\mapsto xpy\).
Each entry carries an integer coefficient. We combine equal
entries by addition and omit all zero products.

Start with just the regular term. At a letter \(s\), retain
the old records and their entries and apply the following rules.
\begin{enumerate}
\item For each old record \(A=(a,i,j,m)\) in increasing
order of number, adjoin, in basis order,
\[
      A_f=(a-1,i,s,m+\delta(f)),\qquad f\in\mathcal E(j,s).
\]
Number each new record by one plus the current maximum.
Recompute this maximum over the surviving records at the
start of a new letter, so numbers above it can be reused.
Put \((-1)^a(e_i,f)\) from \(A_f\) to \(A\).
For the regular record use just \(0_\varnothing=(-1,s,s,0)\)
with entry \((e_s,\varnothing)\) to zero.
\item For an old entry \((p,r):A\to B\) and each \(f\)
as above, copy the coefficient to the following entry.
\[
 \begin{array}{c|c|c}
 \text{condition}&\text{source and target}&\text{entry}\\\midrule
 B\ne0&A_f\longrightarrow B_{rf}&(p,e_s)\\
 B=0&A_f\longrightarrow0_\varnothing&(pf,e_s).
 \end{array}
\]
These two rules tensor with \(T_s\). Indeed \(f\)
is the basis path in the middle of
\(P_{ij}\ot_Z P_s=Ze_i\ot e_jZe_s\ot e_s Z\), where the
two unmarked tensor products are over \(K\).
\item Whenever an identity entry of coefficient
\(\epsilon=\pm1\) occurs, take the lexicographically first
such pair of record numbers \(X\to Y\). No other term can
occur at this pair, by the ordinary path grading.
For every \(c(p,r):A\to Y\) and \(d(f,g):X\to B\)
with \(A\ne X,\ B\ne Y\), add to \(A\to B\)
\begin{equation}\label{eq:schur}
          -\epsilon cd
       \begin{cases}
         (pf,gr),&B\ne0,\\
         (pfr,\varnothing),&B=0 .
       \end{cases}
\end{equation}
Delete \(X,Y\) and all incident entries, leaving the other
numbers unchanged. Repeat until there is no such pair.
\end{enumerate}
For the last rule, elementary changes of basis on a block
\(\left(\begin{smallmatrix}\epsilon&b\\c&d\end{smallmatrix}\right)\)
split off the first identity and leave \(d-c\epsilon b\).
The differential squares to zero, so the isolated isomorphism
forms a contractible subcomplex. This proves
\eqref{eq:schur} and shows that all cancellations preserve
homotopy type even over \(\Z\). Applying any additive functor
preserves these homotopies. This is the cancellation method
of \cite[Lemma~4.2]{BN} in the present basis.

\begin{example}
The first two letters \(78\) give the three new records
\[
 (-1,7,7,0),\qquad (-1,8,8,0),\qquad (-2,7,8,0)
\]
in that order. The entries from the last record to the
first two are \(-(e_7,78)\) and \((78,e_8)\).
At the third letter \(2\), neither \(7\) nor \(8\) is adjacent
to \(2\), so just the record \((-1,2,2,0)\) is added.
For two equal letters \(ss\), the copy with middle path \(e_s\)
cancels the old panel. One obtains \(P_s\sh2\to P_s\to Z\)
in ordinary internal grading, the first map being the
difference of the two loop actions up to sign.
\end{example}

\subsection{The matrix and its exceptional kernel}
Here and below a number assigned to a record is retained until
deletion. The successive numbers of surviving records for \(\wc\)
are given in blocks of six letters, with one column per letter.
\begin{equation}\label{eq:sizes}
\begin{array}{c|rrrrrr}
 \text{block}&1&2&3&4&5&6\\\midrule
 782123&2&4&5&7&8&11\\
 151231&13&18&21&25&27&30\\
 436512&36&43&50&58&70&81\\
 315765&86&90&98&106&123&132\\
 123157&145&151&163&168&177&186\\
 765126&195&214&224&238&251&260
\end{array}
\end{equation}
For an internal degree \(2k\) take from \((a,i,j,m)\)
the paths \(x\in\mathcal E(j,i)\) with \(m+\delta(x)=k\).
Record zero contributes only the eight \(e_i\) at \(k=0\).
Use increasing record number and then basis order.
For each entry the output on \(x\) is
\begin{equation}\label{eq:close}
     (p,r):\ x\longmapsto u^{\delta(r)}r x p,\qquad
     (p,\varnothing):\ x\longmapsto [xp]\in K_v(Z).
\end{equation}
Only an idempotent can survive in the second expression.
There are no odd degrees because the tree is bipartite.

For \(k=5\) the complete list from \eqref{eq:sizes} and
\eqref{eq:close} is as follows. Each number is followed by
the closing path. The first two columns label the input
coordinates \(a,b,c,d,e,f,g,h',i,j,k'\) in order. The primes
distinguish coordinates from the degree variables.
\begin{equation}\label{eq:exceptional}
\begin{array}{r@{\ }l|r@{\ }l|l}
 \multicolumn{2}{c|}{\text{position }-10}&
 \multicolumn{2}{c|}{\text{position }-9}&\text{output}\\\midrule
 876&31&875&z_3&a\\
 1257&e_7&1216&z_7&u(-b-i+k')\\
 1513&51&1255&76&b-u h'\\
 1536&e_5&1512&z_5&c-j\\
 1709&12&1526&z_5&d-u f+i\\
 1722&15&1696&z_1&c-e\\
 1826&21&1708&z_1&a-d+e\\
 1862&e_6&1721&z_1&-a+d+f-g\\
 1925&e_6&1824&z_2&u e-g\\
 1979&65&1859&65&-u d+h'\\
 1981&67&1978&z_6&u i+j+k'
\end{array}
\end{equation}
Setting the first ten outputs to zero gives
\[
 \begin{gathered}
 a=0,\qquad c=d=e=j,\qquad h'=g=uc,\qquad b=u^2c,\\
 f=(u-1)c,\qquad i=(u^2-u-1)c,\qquad k'=(2u^2-u-1)c .
 \end{gathered}
\]
Only units of \(\Z[u,u^{-1}]\) were used as pivots.
The final output becomes
\begin{equation}\label{eq:res}
                    u(u-1)(u+2)c .
\end{equation}
Since \(u\) has infinite order, this gives a one-dimensional
kernel and cokernel just at \(u=-2\). For instance the kernel
there is spanned in the indicated coordinates by
\((0,4,1,1,1,-3,-2,-2,5,1,9)\).
At \(u=2\) the map is invertible.

\subsection{All weights}
To specify the other ranks, the following table gives the
dimensions from left to right in consecutive positions,
the first position \(a_{\min}\), and a maximal minor of each
successive differential. The string after a minor selects the
indices on the larger side of the matrix, starting at zero,
with \(\mathtt a,\mathtt b,\mathtt c\) denoting \(10,11,12\).
An omitted string selects the initial segment of the required
length. On the smaller side take all indices. At record zero
order the idempotents by \(1,\ldots,8\).
\begin{equation}\label{eq:minors}
\begin{array}{c|c|r|ll}
 k&\text{dimensions}&a_{\min}&\text{first minor}&\text{second minor}\\\midrule
 0&8,8&-1&1&\\
 1&6,14,8&-3&u^5\;(\mathtt{013567})&
             -u(u-1)^2\;(\mathtt{01234568})\\
 2&7,13,6&-5&-u^2(1+u)\;(\mathtt{0123467})&
              -u^2\;(\mathtt{01234c})\\
 3&9,17,7&-7&-u^3\;(\mathtt{012345679})&
              -u\;(\mathtt{0123467})\\
 4&9,18,9&-9&u^2(1+u)\;(\mathtt{01234568b})&-u^2\\
 5&11,11&-10&u^2(u-1)(u+2)&\\
 6&2,8,4&-12&u&u^2\;(\mathtt{0146})\\
 7&2,4,2&-14&u&1\\
 8&1,2&-15&1&
\end{array}
\end{equation}
There are no other nonzero terms. For an explicit way of
reproducing the entries, for each source \(A\) and closing
path \(x\) sum the coefficients in \eqref{eq:close} with
fixed target record and output path. If \(D\) is the
resulting submatrix with the selected rows and columns,
number its rows from one. Set \(f(\varnothing)=1\) and
for \(J=\{j_1<\cdots<j_l\}\) set
\[
 f(J)=\sum_{i=1}^l(-1)^{l+i}D_{l,j_i} f(J\setminus\{j_i\}).
\]
Each \(f(J)\) is the minor on the first \(l\) rows and
columns \(J\), giving the displayed polynomial when \(J\)
is the full set of columns of \(D\). Thus the
tables use only the three tensor and cancellation rules,
path multiplication and expansion along the last row.

All these maps have maximal rank for \(u\) of infinite
order except for the corank one in \eqref{eq:res}.
For \(k=3\) the middle dimension left is \(17-9-7=1\)
in position \(-6\). For \(k=6\) it is \(8-2-4=2\)
in position \(-11\). At \(k=8\) the cokernel is a line
in position \(-14\). At \(k=5\) the two positions
\(-10,-9\) each give one line precisely at \(u=-2\).
All other cohomology vanishes. Hence
\begin{equation}\label{eq:base}
 \mathcal P_u(\wc)=
      h^{36}t^3+2h^{37}t^6+h^{38}t^8
        +\mathbf 1_{\{u=-2\}}(h^{36}+h^{37})t^5 .
\end{equation}
\begin{proof}[Proof of \eqref{eq:main}]
Apply Theorem~\ref{thm:sign} to \eqref{eq:base}. The equation
\((-1)^r q=-2\) holds exactly when \(q=2\) and \(r\) is odd.
The translation factor in \eqref{eq:all} is exactly the one
specified by \(E(\rho)=\rho\), \(2N-A_\rho=121\) and
\(N-(a_\rho+A_\rho)/2=15\).
Taking \(r=0,1\) proves the asserted failure on an ordinary
positive braid.
\end{proof}

\section{An infinite family of open words}\label{sec:family}

The weight-ten calculation persists when the repeated letter
is raised to an arbitrary higher power. Set
\[
 x=782123\,151231\,436512\,315765\,12315,\qquad
 y=65126,\qquad b_m=x\,7^m\,y,\qquad L_m=34+m .
\]
Thus \(\wc=b_2\). The next calculation uses complexes of
left projectives only.

\begin{lemma}\label{lem:seven}
For any \(v\) of infinite order, the cohomology of
\(K_v(T_x\ot_Z P_7\ot_Z T_y)\) is one-dimensional in each of
the bidegrees
\[
                      (-8,8),\quad(-9,10),\quad(-12,14)
\]
and zero elsewhere, with cochain position written first.
\end{lemma}
\begin{proof}
Before taking the quotient the complex is
\(T_x e_7\ot_K e_7T_y\).
The assignment
\[
 [a\ot b]\longmapsto
          (-1)^{p_a p_b}v^{|a|}\,b\ot_Z a
\]
identifies the quotient with \(e_7T_{yx}e_7\), where \(p_a,p_b\)
are cochain positions and \(|a|\) is internal degree.
Indeed replacing \(a\) by \(ca\) contributes the factor
\(v^{|c|}\), exactly the one from replacing \(b\) by
\(b D_v(c)\). The reverse interchange with reciprocal scalar
is well defined because \(bc\ot a=b\ot ca\)
corresponds to \([a\ot bc]=v^{-|c|}[ca\ot b]\)
for homogeneous \(c\in Z\).
The sign gives the usual interchange of cochain complexes.

Here are the short one-sided recurrences for \(T_{yx}e_7\).
Begin with record zero for \(Q_7\) at \((0,7,0)\).
A record \((a,i,d)\) means \(Q_i\sh d\) in position \(a\),
with \(d\) in ordinary internal degrees. Read \(yx\) from
right to left. At a letter \(s\), retain all old records
and entries. For every old \(A=(a,i,d)\) in increasing order
and each \(f\in\mathcal E(s,i)\), add
\(A_f=(a-1,s,d+|f|)\) and the map \(f:A_f\to A\).
For this calculation give each new record the next
unused integer in succession, without reusing deleted
numbers. An old entry \(c p:A\to B\) gives
\(-c e_s:A_f\to B_{fp}\) whenever \(fp\ne0\).
The minus sign comes from the new factor on the left in
position \(-1\). Cancel the lexicographically first available
identity of coefficient \(\pm1\) as in \eqref{eq:schur},
now using just one path on each map.

The successive lengths of the lists, grouped by the letters
in the order just specified, are
\[
\begin{array}{c|rrrrrr}
 513215&1&1&1&1&1&1\\
 675132&2&1&2&3&4&5\\
 156341&6&7&7&7&8&8\\
 321513&9&9&10&10&9&8\\
 212876&8&8&8&8&9&10\\
 2156&10&12&14&15
\end{array}
\]
Of the final fifteen records only four have
\(e_7Ze_i\ne0\). They are listed below.
\[
 \begin{array}{c|rrrr}
 \text{record}&96&129&130&131\\\midrule
 (a,i,d)&(-8,7,8)&(-9,6,9)&(-9,6,9)&(-12,6,13).
 \end{array}
\]
The only entry between them is \(a_{67}:129\to96\).
After applying \(e_7\) on the left it sends \(a_{76}\)
to \(z_7\). This leaves \(e_7\) at record \(96\) and
\(a_{76}\) at records \(130,131\), proving the assertion.
\end{proof}

\newpage
\begin{theorem}\label{thm:family}
For \(m\ge2\), \(r\ge0\), put
\[
  \varepsilon_{q,r}=
             \mathbf 1_{\{q=2,\ r\ \mathrm{odd}\}} .
\]
Then
\begin{align}
 \frac{P_\rho(\Delta^r b_m;h,t)}
      {h^{121r+L_m}t^{15r}}
   ={}&t^3+h t^6+\varepsilon_{q,r}(1+h)t^5
          \notag\\[-2pt]
      &+\sum_{j=1}^{m-1}h^j(t^{5+j}+h t^{7+j})
       +\sum_{j=2}^{m-1}h^{j-1}t^{4+j}.
 \label{eq:family}
\end{align}
Empty sums are zero. At \(q=2\) each \(b_m\) violates the
half-twist identity.
\end{theorem}
\begin{proof}
Fix \(u=v^{-2}\) of infinite order and abbreviate
\(C_m=K_v(T_{b_m})\).
Including \(Z\) in position zero of the last new factor
\(T_7\) gives a degreewise split inclusion of complexes
before applying \(K_v\). The split property in each
cochain position ensures a short exact sequence afterwards,
\[
  0\longrightarrow C_{m-1}\longrightarrow C_m
       \longrightarrow
  K_v(T_x\ot_Z T_7^{\otimes_Z(m-1)}\ot_Z P_7\ot_Z T_y)[1]
       \longrightarrow0 .
\]
Here the shift is identified using the usual tensor signs.
Cancelling the middle idempotent in \(T_7\ot_Z P_7\)
gives \(P_7\sh2[1]\) by a bimodule homotopy equivalence.
Thus the quotient is homotopy equivalent to
\[
              K_v(T_x\ot_Z P_7\ot_Z T_y)
                     \sh{2m-2}[m].
\]

Start at \(m=2\) with \eqref{eq:base}, and suppose \(m\ge3\).
Put \(j=m-1\).
By Lemma~\ref{lem:seven} the new quotient has lines at
\begin{equation}\label{eq:quotdeg}
  (-9-j,8+2j),\qquad(-10-j,10+2j),\qquad(-13-j,14+2j).
\end{equation}
No connecting map to \(H^\bullet(C_{m-1})\) can be nonzero.
Indeed by induction the old bidegrees consist of the base
list in Section~\ref{sec:cert} and \eqref{eq:quotdeg} with
smaller indices \(2\le j'<j\). A connecting map preserves
internal degree \(d\) and increases the cochain position \(a\)
by one. For the first two lines \(a+d/2=-5\), so the
target would have \(a+d/2=-4\) with \(d\ge12\).
The only possible old line with value \(-4\) has \(d=10\).
The last new line has internal degree strictly larger than
every old one. This proves the vanishing and the asserted
induction on bidegrees.

By \eqref{eq:Fb}, after removing the length factor \(h^{L_m}\),
the new monomials are \(h^{j-1}t^{4+j}\),
\(h^j t^{5+j}\), and \(h^{j+1}t^{7+j}\).
Summing from the base case and using \eqref{eq:all} gives
\eqref{eq:family}. In particular the discrepancy after the
single prescribed translation at \(q=2\) is
\(h^{L_m}(1+h)t^5\). As the lengths \(L_m\) are distinct,
these are infinitely many different positive braids.
This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\begin{example}
For \(m=3\), the right side of \eqref{eq:family} is
\[
        t^3+3h t^6+h^2(t^7+t^8)+h^3t^9
                       +\varepsilon_{q,r}(1+h)t^5 .
\]
The two extra copies remain in consecutive degrees even
as the number of other copies grows with \(m\).
\end{example}

\clearpage
\appendix
\section{How the repeated letter produces the factor
\texorpdfstring{\(u+2\)}{u+2}}\label{sec:mesh}

This appendix derives the cohomology in internal degree ten
directly from short paths in the tree. The calculation exhibits
the relation contributed by the second occurrence in the pair
\(77\). It also gives a proof of the discrepancy that does
not require the full list of minors in \eqref{eq:minors}.
Throughout this appendix \(u=v^{-2}\) has infinite
multiplicative order, as for \(u=\pm q\).

Move the final \(6\) of \(\wc\) to the front and put
\[
 x'=678212\,315123\,143651\,231576\,512315,\qquad y'=6512,
 \qquad w=x'7y',\qquad \beta=x'77y'.
\]
Cyclic rotation preserves the complex up to isomorphism.
In fact for graded bimodule complexes \(M,N\) the map
\[
 K_v(M\ot_Z N)\longrightarrow K_v(N\ot_Z M),
 \qquad [a\ot b]\longmapsto
       (-1)^{p_a p_b}v^{|a|}[b\ot a]
\]
uses the cochain positions \(p_a,p_b\).
The factor \(v^{|a|}\) interchanges the balance over \(Z\)
with the relation in \eqref{eq:K}. The inverse sends
\([b\ot a]\) to \((-1)^{p_a p_b}v^{-|a|}[a\ot b]\).

\subsection{A complex of paths}
Use the doubled graph with an additional loop \(\tau_i\) at
each vertex, and let \(\Lambda\) be its free path algebra.
We distinguish these loops from the socle loops of \(Z\).
An arrow has bidegree \((0,1)\), a loop \((-1,2)\), with
cohomological degree first and length second. Concatenate
paths from left to right. Write \(ij\) for an arrow and
use a repeated vertex \(ii\) in a string to denote \(\tau_i\).
The differential \(\partial\) is the graded derivation with
\[
             \partial\tau_i=\sum_{j\sim i}(ij)(ji),
                  \qquad \partial(ij)=0 .
\]
Its square is zero on generators, hence on the algebra.
The degree-zero relations \(\sum_{j\sim i}(ij)(ji)=0\)
are the preprojective relations, also called mesh relations.
Here all signs at a fixed vertex agree because the tree
has a bipartite orientation.
For a word \(a\) let \(C_a\) be the quotient of \(\Lambda\)
by paths whose vertex strings are not subsequences of \(a\).
This is a differential ideal because expansion of a loop
inserts a vertex. Write \(C=C_\beta\) and
\(C^k_{ij,d}=e_i C^k_d e_j\), with \(d\) denoting length.
Let \(\xi\) act on both path algebras by \(1\) on an
outward arrow, by \(u\) on an inward arrow and by \(u\)
on each loop. Here outward means away from vertex \(1\).
On \(\Lambda\) this action commutes with \(\partial\).
After the cyclic rotation we use \(\xi^{-1}\) for the dilation
in \eqref{eq:K}. Indeed on \(Z\) we have
\(D_v^{-1}=g\,\xi(-)\,g^{-1}\) with
\(g=\sum_i v^{d_i}e_i\), as one checks on the arrows.
Thus the quotient is unchanged up to isomorphism.

Consider the linear dual of the internal degree-ten complex
of \(K_v(T_\beta)\), with degree \(s\) dual to position
\(-s\), using transpose differentials.
A basis vector before taking the dual selects \(s\) positions of
\(\beta\) and chooses a basis path of \(Z\) in each intervening
gap and in the gap from the last to the first. This follows
by splitting all the middle tensor products and then using
\eqref{eq:corner}. The empty selection contributes nothing.
Deleting the \(j\)-th selected position multiplies the two
incident paths with sign \((-1)^{j-1}\). At the last
position the incoming path is first acted on by \(\xi\),
since \eqref{eq:corner} moves the rightmost factor to the
left by the inverse dilation.

Join consecutive selected positions separated by identity
paths into a block, leaving the closing gap separate.
In the resulting smaller complex a basis element is a list
of block colours occurring as a subsequence, with positive
basis paths in the internal gaps and one closing path.
Project to this list if every block has size one, and to
zero otherwise, forgetting the actual indices in \(\beta\).
The differential on lists is the same deletion rule.
To see that the projection is a chain map, the only
additional case with nonzero projected deletions is a single
block of size two and all other blocks singletons. The two
deletions in that block cancel, since \(\xi(e_i)=e_i\).

Here is a proof that this projection is a quasi-isomorphism.
Filter both complexes by the number of blocks. For a fixed
list with \(k\) blocks, the associated graded part of the
source is, up to a shift, the cellular chain complex of
a union of products of simplices. A cell consists of
nonempty sets of occurrences of each colour, one set per
block, with every index in a block strictly earlier than
every index in the next block. The dimension is
\(\sum_{a=1}^k(n_a-1)\), where \(n_a\) are the set sizes.
The sign change \((-1)^{\sum_a(a-1)(n_a-1)}\) turns the
deletion signs into the product boundary signs.
In barycentric coordinates, move the probability vector
in the first block linearly to the earliest possible
occurrence, keep it there, and continue in order.
The supports still satisfy the inequalities at every
stage, since the new index is no later than any index in
the block being moved. This contracts the space to the
greedy subsequence. The projection on this graded part
is its augmentation, proving the assertion by the finite
filtration.

In the transpose of the smaller complex the internal gaps
specify a path in \(C\), and the closing path has length
\(r=0,1,2\). With \(s\) blocks the number of internal
loops is \(10-r-(s-1)\).
At \(s=9\) write the cochain, in decreasing order of
\(r\), as
\[
       m_i\in C^0_{ii,8},\qquad
       h_{ij}\in C^{-1}_{ij,9}\ (i\sim j),\qquad
       l_i\in C^{-2}_{ii,10}.
\]
In suitable signed bases the cocycle equations are
\begin{align}
 \partial h_{ij}&=(ij)m_j-m_i\xi(ij),\label{eq:mesh1}\\
 \partial l_i&=R_i=\tau_i m_i-u m_i\tau_i
       -\sum_{j\sim i}\bigl((ij)h_{ji}+h_{ij}\xi(ji)\bigr).
       \label{eq:mesh2}
\end{align}
To verify the signs, multiply each coordinate by the
product of \(\sigma_j=(-1)^{d_j}\) over its internal
loops \(\tau_j\). Expansion of a loop at internal gap
\(a\), numbered from one, has original sign \((-1)^a\).
If \(k\) earlier gaps were loops and the path starts at \(i\),
then \(\sigma_j=\sigma_i(-1)^{a-1-k}\).
The rescaled internal differential is therefore
\(-\sigma_i\partial\).
Write the rescaled coordinates as \(m_i,\sigma_i h_{ij},l_i\).
For the transpose from nine blocks to ten, inserting at
the beginning has sign \(+\), and inserting at the end has
sign \(-\) and applies \(\xi\) to the inserted path.
An endpoint loop also contributes its \(\sigma_i\).
This gives \eqref{eq:mesh1} and \eqref{eq:mesh2}.
Endpoint insertions decrease the closing length. Consequently
one may subtract a \(\partial\)-boundary from any of
\(m,h,l\) by a total boundary that changes only that group
and possibly the later ones. In particular the classes of
the \(m_i\) are unchanged by total boundaries.
Substitution of \eqref{eq:mesh1} into
\(\partial R_i\) gives zero.

\subsection{The contribution of the doubled letter}
We spell out the elementary ideal argument for the dimensions.
It uses the path ideals in the derived preprojective algebra
of Mizuno and Yang \cite[\S3]{MY}. For the relation with
layers in the ordinary preprojective algebra see
\cite{AIRT,IRRT}.

Put \(S_i=K e_i\) and \(S'_i=K e_i\) for the simple left
and right modules supported at \(i\), all positive paths
acting by zero. Let \(J_i=\ker(\Lambda\to K e_i)\)
and \(J_a\) be the product of the ideals for the letters
of \(a\) in order. As a graded right module \(J_i\) is
freely generated over the respective vertex idempotents
by the \(e_j\) for \(j\ne i\), the arrows out of \(i\)
and \(\tau_i\). Indeed one splits off the first edge
exactly when the path starts at \(i\).
The differential of a generator uses earlier generators
in this ordering. Filtering by the ordering therefore
shows that tensoring with \(J_i\) preserves quasi-isomorphisms,
since the successive quotients are direct sums of shifts
of vertex projectives. The analogous statement holds on the
left by splitting off the last edge.

Multiplication identifies the tensor product of \(J_i\)
with a following path ideal with their product, by the
unique first split. On iteration a match with a letter
of \(a\) consumes one edge, and a mismatch consumes none.
A path is excluded from \(J_a\) exactly when its last
vertex is matched with no edge left. This is the greedy
subsequence test, so \(C_a=\Lambda/J_a\).
All these products compute tensor products without a
higher correction by the filtration above.

Set \(F_i=J_i\ot_\Lambda-\) and write \(F_a\) for a product.
For nonneighbours the two orders of ideals give the same
product. For neighbours \(J_{iji},J_{jij}\) are both
quasi-isomorphic to their sum by inclusion. Indeed the
two quotients of the sum are the contractible pairs
\(\tau_i\mapsto iji\) and \(\tau_j\mapsto jij\),
respectively, by the subsequence description. Consequently
braid moves preserve the action up to quasi-isomorphism
on the modules used below. More explicitly, the inclusions
may first be tensored with a resolution of the input by
filtered free modules. Using the filtrations on the two
products then gives the assertion on the original input.

From the displayed generators,
\[
 F_iS_i=S_i[1]\sh2,\qquad
 F_iS_j=S_j\quad(i\ne j,\ i\not\sim j).
\]
For \(i\sim j\) there are
\[
     0\longrightarrow S_i\sh1\longrightarrow F_iS_j
                \longrightarrow S_j\longrightarrow0,
       \qquad F_i F_j S_i\simeq S_j\sh1 .
\]
In the last calculation \(\tau_i\ot e_i\) maps to
\((ij)\ot(ji)\), leaving \(e_j\ot(ji)\) in degree zero.

If \(a i\) is reduced, \(F_aS_i\) has cohomology only
in degree zero. Induct on the length of \(a=a'j\).
The empty word is immediate and the nonadjacent case
uses commutation. If \(i\sim j\) and \(a'i\) is reduced,
apply \(F_{a'}\) to the short exact sequence for \(F_jS_i\).
Otherwise the exchange property gives a reduced expression
\(a'=a''i\), and we may pass to it by braid moves.
Now \(a''j\) is reduced. Otherwise \(a''\) would admit
a reduced expression ending in \(j\). Changing the final
\(jij\) in \(a\) to \(iji\) would contradict reducedness
of \(ai\). The formula for \(F_iF_jS_i\) finishes the
induction. Since
\[
             \ker(C_{ai}\to C_a)=F_a S_i\ot_K S'_i
\]
by tensoring the defining sequence of \(J_i\), this
also proves that \(C_a\) has cohomology only in degree
zero when \(a\) is reduced.

For the dimensions, start with columns \(L_j=\mathbf e_j\)
and a zero matrix \(B(z)\), where \(z\) records length.
At each successive letter \(j\) of \(w\), set \(p=L_j\),
add \(p\) to column \(j\) of \(B(z)\), then update
\begin{equation}\label{eq:update}
            L_j\gets -z^2 p,\qquad
            L_i\gets L_i+z p\quad(i\sim j).
\end{equation}
These temporary columns are the graded Euler vectors of
\(F_{\rm prefix}S_i\), by the formulas above, and \(B(z)\)
is the graded Euler matrix of \(C_w\).
At \(z=1\) the successive sums of the entries of \(p\) are
\[
 \begin{array}{rrrrrr|rrrrrr|rrrrrr}
 1&2&3&1&2&1&3&2&6&4&5&3&4&7&8&7&9&13\\
 12&5&4&8&8&18&10&14&6&13&5&9&10&11&2&6&5&
 \end{array}
\]
and these are the heights of the successive roots, since
the updates are then simple reflections. Their positivity
proves that \(w\) is reduced. Thus \(B(z)\) gives actual
dimensions.

By the subsequence test \(J_7/J_7^2\) is spanned by
\(\tau_7\). Tensor its defining short exact sequence
with \(J_{x'}\) on the left and \(J_{y'}\) on the right.
The graded freeness over the respective idempotents
preserves exactness, giving
\[
 \ker(C\to C_w)\simeq
        \bigl(F_{x'} S_7\bigr)\ot_K
        \bigl(S'_7\ot_\Lambda J_{y'}\bigr)[1]\sh2 .
\]
Both factors before the shift have cohomology only in
degree zero by reducedness of \(x'7\) and \(7y'\), using the
right-module version of the same argument for \(7y'\).
Their graded dimension vectors, from \eqref{eq:update}
on \(x'\) and the reverse of \(y'\), are
\[
 \begin{gathered}
 (z^7+z^9,z^8,z^6,z^5,z^6+z^8,z^7+z^9,z^8,0),\\
 (z^3,z^4,0,0,z^2,z,1,0).
 \end{gathered}
\]
It follows that \(H^0 C=H^0 C_w\), \(H^{<-1}C=0\).
In \(H^{-1}C\) the diagonal corners of length eight
are zero. The nonzero directed edge corners of length nine
are \(56,67\), and the nonzero diagonal corners of length
ten are \(55,66,77\), all lines. In \(H^0 C\) the diagonal
of \([z^{10}]B(z)\) is \((0,0,0,0,0,1,0,0)\).
The remaining dimensions we need from \eqref{eq:update}
are given by the basis sizes below.

\subsection{The equations on the directed edges}
In \(H^0 C\) put
\[
                a=121,\qquad b=131,\qquad c=151 .
\]
These are excursions from vertex \(1\). We have
\(a+b+c=0\) and \(a^2=b^3=0\). The square relation
uses the mesh at \(2\). For the cube, replace both
occurrences of \(313\) in \(1313131\) by \(-343\)
and use \(434=0\).

For a corner \(ij\), an excursion word will include the
implicit shortest path from \(i\) to \(1\) before it
and from \(1\) to \(j\) after it. At a peak of distance
at least two from \(1\), the mesh replaces the peak by
minus the valley one step nearer the centre. This process
terminates since it lowers the sum of the distances.
In the required lengths a path avoiding \(1\) cannot
remain after reduction. Such a path with no peak would
have length strictly less than \(d_i+d_j\), whereas
the lengths considered are at least \(d_i+d_j\).
The remaining paths have just the two shortest end
segments and the excursions at \(1\). After substituting
\(c=-a-b\), a spanning list in length \(d\) therefore
consists of the words of length \((d-d_i-d_j)/2\)
in \(a,b\) avoiding \(aa\) and \(bbb\).

The table gives the nonzero diagonal corners in length eight
and directed edge corners in length nine. In the last
column each string fails the subsequence test in \(\beta\).
Lowering its peaks gives, up to sign, the corresponding
zero word in the preceding column. The symbol \(*\) means
that the implicit end segment produces \(212=0\).
\begingroup
\small
\setlength{\arraycolsep}{4pt}
\begin{equation}\label{eq:meshbasis}
\begin{array}{c|l|l|l}
 ij&\text{basis}&\text{zero words}&\text{witnesses}\\\midrule
 11&abab,abba,baba&babb,cccc&131213431,\ 156787651\\
 22&bab&aba,abb,bba&*,*,*\\
 33&aba&abb,bab,bba&312131343,\ 313121313,\ 343131213\\
 55&aba,bab&abb,ccc&512134315,\ 515151515\\
 66&ab,ba&cc&651565656\\
 77&a&c&765151567\\\midrule
 12&abab&abba,baba,babb,cccc&*,*,\ 1312134312,\ 1567876512\\
 13&abba&abab,babb,bbab,ccba&
           1213121313,\ 1312131343,\ 1313121313,\ 1515131213\\
 15&abab&babb,bbcc,accc,bccc&
           1312134315,\ 1343151515,\ 1215678765,\ 1315678765\\
 21&baba&abab,abba,babb,cccc&*,*,\ 2131213431,\ 2156787651\\
 51&abab&abba,baba,babb,cbab&
           5121343121,\ 5131213121,\ 5131213131,\ 5151312131\\
 56&bab&abb,acc,bcc&5121343156,\ 5121565656,\ 5131565656\\
 65&aba,bab&abb,ccc&6512134315,\ 6515151515\\
 67&ba&ac,bc&6512156567,\ 6513156567\\
 76&ab&bb,cc&7651343156,\ 7651515156
\end{array}
\end{equation}
\endgroup
For instance the five possible words with four excursions
are \(abab,abba,baba,babb,bbab\). At \(15\) the first
two zero words eliminate \(babb,bbab\). The last two
then give \(abba=-abab\) and \(baba=0\).
At \(13\), \(ccba=(ab+ba+bb)ba=abba+baba\), so the last
zero word gives \(baba=-abba\). For three excursions the
four candidates are \(aba,abb,bab,bba\), with
\(ccc=-(aba+abb+bab+bba)\). For two they are \(ab,ba,bb\),
with \(cc=ab+ba+bb\). These substitutions give the
spanning lists in the table. Their sizes equal the
diagonal and directed edge coefficients in
\eqref{eq:update}, proving independence.

Use coordinates \((A,B,C'),D,E,(F,G),(H,I),J\)
for the classes of the \(m_i\) in the first six bases of
\eqref{eq:meshbasis}. For an outward arrow \(ij\),
multiplication on the left of the initial segment from
\(j\) to \(1\) gives \((-1)^{d_i}\) times the initial
segment from \(i\) followed by the excursion on that arm.
This is exactly \(d_i\) peak reductions. The reverse
rule holds on the final segment. Thus the classes of
\eqref{eq:mesh1} give the following equations in the
order of the directed edges of the table.
\begin{equation}\label{eq:meshlinear}
\begin{array}{lll}
 D=A,&-E=B-C',&-G=A-B,\\
 C'=uD,&A=-uF,&H-I=G,\\
 (F,G)=u(H,I),&-J=I,&H-I=-uJ .
\end{array}
\end{equation}
For example at \(56\) the left multiplication gives
\(-c(Hab+Iba)=Hbab+Ibba\) after \(abb=0\) and
\(acc=bcc=0\) are imposed, which is \((H-I)bab\).
At \(65\) the two shortest segments require no reduction
and the two coordinate pairs agree up to \(u\).

The solutions are parametrized by \(I\). Explicitly
\[
 \begin{gathered}
 J=-I,\quad H=(u+1)I,\quad G=uI,\quad F=u(u+1)I,\\
 D=A=-uF,\qquad B=A+G,\qquad C'=uA,\qquad E=C'-B .
 \end{gathered}
\]
For these values all equations \eqref{eq:mesh1} admit
solutions by the definition of \(H^0 C\). Subtracting
total boundaries we can take the \(m_i\) to be the
indicated linear combinations of the actual basis paths.

\subsection{The obstruction at the second seven}
For a string with one symbol \(*\) let brackets mean the
functional extracting the coefficient with \(*=2\)
minus that with \(*=3\). Consider
\[
 \begin{array}{ll}
 f_5=[51{*}1567765],& f_{56}=[51{*}156776],\\
 f_6=[651{*}156776],&f_{67}=[651{*}15677],\\
 f_7=[7651{*}15677].&
 \end{array}
\]
All ten strings are allowed. They are cycles, since
neither \(767\) nor \(787\) in place of the indicated
\(77\) gives an allowed string. Each functional is
zero on boundaries. A contribution would contract a
backtrack outside the marked loop, and the only possibility
is \(1{*}1\), for which the two choices occur with equal
sign. Each functional is one on the first of its two
strings. Thus these are coordinates on the five lines
of \(H^{-1}C\) found above.

Put \(f_{15}=[1{*}1567765]\). The same boundary
argument applies. Since \(H^{-1}C_{15,9}=0\),
\(f_{15}(h_{15})\) is determined by
\(\partial h_{15}\). To evaluate it, work in length
nine at \(15\) modulo every mesh except the one at
vertex \(7\). Set
\[
          X=\partial(121567765),\qquad
          Y=\partial(131567765).
\]
On boundaries the functional
\(\partial h\mapsto f_{15}(h)\) vanishes on all the
meshes just imposed, because their preimages have a
loop at a vertex different from \(7\). It takes
\(X,Y\) to \(1,-1\), respectively.
At \(15\), the zero words \(babb,bbcc\) of
\eqref{eq:meshbasis} still vanish since their reductions
avoid the mesh at \(7\). The other two relations become
\[
                        accc=-X,\qquad bccc=-Y .
\]
For this, straighten the terminal \(ccc\) and its final
segment \(15\), changing the sign at each step.
\[
   15151515,\quad15651515,\quad15651565,\quad15656565,
         \quad15676565,\quad15676765 .
\]
After the initial \(a\) the last string gives precisely the
allowed term of \(X\), since expanding the marked \(77\)
through \(8\) is forbidden. The calculation with \(b\)
gives \(Y\). Expanding \(c=-a-b\) gives
\(abba=X-abab,\ baba=Y\) in this intermediate quotient.
In particular
\[
   (15)m_5=-F Y-G\,abab,\qquad
   m_1(15)=(A-B)abab+B X+C'Y.
\]
Since \(A-B=-G\), the difference and \eqref{eq:mesh1}
give
\begin{equation}\label{eq:h15}
           f_{15}(h_{15})=F-B+C'=u^2(2-u^2)I .
\end{equation}

We now evaluate \eqref{eq:mesh2} on the other marked
strings. Reading their first and last steps gives
\begin{align*}
 f_7(R_7)&=-uJ-f_{67}(h_{67}),\\
 f_6(R_6)&=-u f_{67}(h_{67})-f_{56}(h_{56}),\\
 f_5(R_5)&=-u f_{56}(h_{56})-f_{15}(h_{15}).
\end{align*}
For instance \(7651{*}15677\) begins with \(76\)
and ends in the marked loop, giving the two contributions
in the first equation. We can add arbitrary cycles to
\(h_{67}\) and \(h_{56}\). The first two equations for
vanishing determine these two classes uniquely relative
to any chosen solutions. The remaining equation is
\[
 \begin{aligned}
 0&=u^2 f_7(R_7)-u f_6(R_6)+f_5(R_5)\\
  &=-u^3 J-f_{15}(h_{15})\\
  &=u^2(u-1)(u+2)I .
 \end{aligned}
\]
Here \(-u^3J\) comes from the loop made possible by
doubling the \(7\). Together with \eqref{eq:h15} this
accounts for the factor \(u+2\).

Every other corner of the obstruction group is zero.
Hence for each permitted \(I\) there exist \(l_i\)
as in \eqref{eq:mesh2}. If \(I=0\), subtract boundaries
to make \(m=0\). The \(h\)'s are then cycles, and the
first two evaluations force their classes to vanish.
After subtracting boundaries to make \(h=0\), the \(l_i\)
are cycles in degree \(-2\), hence themselves boundaries.
Thus the cohomology at nine blocks is a line for \(u=-2\)
and zero otherwise.

Finally filter the transpose by the closing length \(r\)
and take the internal differential first. A group
\(H^k C\) with closing length \(r\) has block count
\(s=11-r+k\). The dimensions just obtained give
\[
\begin{array}{c|ccc}
              &r=2&r=1&r=0\\\midrule
 H^0 C        &10&10&1\\
 H^{-1} C     &0&2&3
\end{array}
\]
with all other rows zero. The only term at \(s=11\)
is the length-ten line at \(66\) in \(H^0 C\).
The first differential onto it is surjective.
Choose a length-ten arrow path representing a nonzero
class at \(66\). It starts with \(6j\), where \(j=5\) or \(7\).
Removing this arrow gives a path from \(j\) to \(6\).
Reinserting at the beginning recovers the chosen class
up to a nonzero scalar. The term inserted at the other
end lies at \(jj\), where the length-ten group in \(H^0 C\)
vanishes.
Thus only \(s=9,10\) can survive. The alternating
dimension is \(-12+13-1=0\), so these two dimensions
are equal. Dualizing back proves that the entire contribution
in internal degree ten is
\(\mathbf 1_{\{u=-2\}}(h^{36}+h^{37})t^5\), as claimed.

\section{The differential for the word of length 156}\label{sec:direct}

The two exceptional \(\rho\)-multiplicity lines can also be
obtained from the ordinary positive word \(\Delta\wc\) itself.
This gives a derivation of the counterexample from
Proposition~\ref{prop:cube} without using
Proposition~\ref{prop:long}, Lemma~\ref{lem:bar} or
Theorem~\ref{thm:sign}.

\begin{proposition}\label{prop:direct}
Let \(u=v^{-2}\) have infinite multiplicative order and let
\(M(u)\) denote the matrix in \eqref{eq:exceptional}.
With the conjugate dilation and the bases of
Section~\ref{sec:cert}, the internal degree \(40\) complex
of \(K_v(T_{(14682357)^{15}\wc})\) after cancellation is
\[
       K^{11}\xrightarrow{\ D_{\rm row}M(-u)D_{\rm col}\ }K^{11}
                      \qquad\text{in positions }-39,-38 .
\]
The two diagonal matrices have entries \(1\) except for
entries \(-1\) at indices \(1,9\) for \(D_{\rm row}\)
and \(1,3,5,7,10\) for \(D_{\rm col}\), counting from one.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:coxword} and start the three recurrence
rules with record zero. After each block \(14682357\)
the number of records is given by the next entry in
\[
  16,56,120,207,311,430,557,685,812,931,1035,1122,1186,1226,1241.
\]
For each of the remaining \(36\) letters the number is
\(1240\) plus the corresponding entry of \eqref{eq:sizes}.
Among the final \(1500\) records select each closing path
\(x\) with \(m+\delta(x)=20\), where \(m\) is the fourth
component of the record. The complete lists, in order, are
\[
\begin{array}{r@{\ }l|r@{\ }l|l}
 \multicolumn{2}{c|}{\text{position }-39}&
 \multicolumn{2}{c|}{\text{position }-38}&\text{output}\\\midrule
 55770&31&55768&z_3&a\\
 58871&e_7&58644&z_7&u(b+i-k')\\
 60719&51&58865&76&b+u h'\\
 60895&e_5&60717&z_5&-c+j\\
 61992&12&60784&z_5&d+u f+i\\
 62060&15&61926&z_1&-c+e\\
 62706&21&61990&z_1&-a-d-e\\
 62955&e_6&62057&z_1&a+d+f+g\\
 63157&e_6&62701&z_2&-u e-g\\
 63477&65&62952&65&u d+h'\\
 63483&67&63475&z_6&-u i-j+k'
\end{array}
\]
The last column is obtained by summing
\eqref{eq:close} for each output record, with the input
coordinates named as in \eqref{eq:exceptional}.
Comparing the rows gives the asserted signs.
\end{proof}

The displayed differential has determinant
\(-u^2(u+1)(u-2)\), and deleting row
two and column two gives the minor \(u^2\).
At \(u=2\) the rank is ten and the kernel contains
\[
                 (0,-4,1,-1,1,3,-2,2,-5,1,-9).
\]
The kernel and cokernel therefore contribute one copy each
in degrees \(156-39+40=157\) and \(156-38+40=158\)
of weight \(40\). For the original word the determinant
of \(M(2)\) is \(16\), so the weight-ten complex is acyclic.
By Proposition~\ref{prop:label} the conjectured identity
would equate the weight-ten \(\rho\)-multiplicities in degrees
\(36,37\) with the weight-forty multiplicities in degrees
\(157,158\), respectively. This gives the contradiction directly.


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{2pt plus 1pt minus 1pt}
\setlength{\parsep}{0pt}
\bibitem{AIRT}
C.~Amiot, O.~Iyama, I.~Reiten and G.~Todorov,
Preprojective algebras and \(c\)-sortable words,
\arX{1002.4131}.

\bibitem{BN}
D.~Bar-Natan, Fast Khovanov homology computations,
\emph{J. Knot Theory Ramifications} \textbf{16} (2007),
243--255, \arX{math/0606318}.

\bibitem{BBD}
A.~A.~Beilinson, J.~Bernstein and P.~Deligne,
Faisceaux pervers, \emph{Ast\'erisque} \textbf{100} (1982), 5--171.

\bibitem{BPW}
A.~Beliakova, K.~K.~Putyra and S.~M.~Wehrli,
Quantum link homology via trace functor I,
\arX{1605.03523}.

\bibitem{BL}
J.~Bernstein and V.~Lunts,
\emph{Equivariant Sheaves and Functors},
Lecture Notes in Mathematics \textbf{1578}, Springer, 1994.

\bibitem{BY}
R.~Bezrukavnikov and Z.~Yun,
On Koszul duality for Kac--Moody groups,
\emph{Represent. Theory} \textbf{17} (2013), 1--98,
\arX{1101.1253}.

\bibitem{BDR}
C.~Bonnaf\'e, O.~Dudas and R.~Rouquier,
Translation by the full twist and Deligne--Lusztig varieties,
\emph{J. Algebra} \textbf{558} (2020), 129--145,
\arX{1810.09403}.

\bibitem{BMM}
M.~Brou\'e, G.~Malle and J.~Michel,
\href{https://www.numdam.org/item/AST_1993__212__7_0/}{Generic
blocks of finite reductive groups},
\emph{Ast\'erisque} \textbf{212} (1993), 7--92.

\bibitem{WeilII}
P.~Deligne, \href{https://doi.org/10.1007/BF02684780}{La conjecture
de Weil, II}, \emph{Publ. Math. IH\'ES} \textbf{52} (1980), 137--252.

\bibitem{DL}
P.~Deligne and G.~Lusztig,
\href{https://doi.org/10.2307/1971021}{Representations of reductive
groups over finite fields}, \emph{Ann. of Math.} (2)
\textbf{103} (1976), 103--161.

\bibitem{DMR}
F.~Digne, J.~Michel and R.~Rouquier,
\href{https://doi.org/10.1016/j.aim.2006.06.001}{Cohomologie
des vari\'et\'es de Deligne--Lusztig},
\emph{Adv. Math.} \textbf{209} (2007), 749--822,
\arX{math/0410454}.

\bibitem{EH}
B.~Elias and M.~Hogancamp,
Drinfeld centralizers and Rouquier complexes,
\arX{2412.20633}.

\bibitem{Eteve}
A.~\'Et\`eve,
Generic unipotent representations of finite reductive groups,
\arX{2611.16014}.

\bibitem{GM}
M.~Geck and G.~Malle,
\emph{The Character Theory of Finite Groups of Lie Type:
A Guided Tour}, Cambridge University Press, 2020.

\bibitem{GHW}
E.~Gorsky, M.~Hogancamp and P.~Wedrich,
Derived traces of Soergel categories,
\emph{Int. Math. Res. Not. IMRN} \textbf{2022} (2022),
11304--11400, \arX{2002.06110}.

\bibitem{Grant}
J.~Grant, Lifts of longest elements to braid groups acting on
derived categories, \emph{Trans. Amer. Math. Soc.}
\textbf{367} (2015), 1631--1669, \arX{1207.2758}.

\bibitem{HK}
R.~S.~Huerfano and M.~Khovanov,
A category for the adjoint representation,
\emph{J. Algebra} \textbf{246} (2001), 514--542,
\arX{math/0002060}.

\bibitem{Humphreys}
J.~E.~Humphreys, \emph{Reflection Groups and Coxeter Groups},
Cambridge Studies in Advanced Mathematics \textbf{29},
Cambridge University Press, 1990.

\bibitem{IRRT}
O.~Iyama, N.~Reading, I.~Reiten and H.~Thomas,
Lattice structure of Weyl groups via representation theory
of preprojective algebras, \arX{1604.08401}.

\bibitem{KMMZ}
T.~Kildetoft, M.~Mackaay, V.~Mazorchuk and J.~Zimmermann,
Simple transitive \(2\)-representations of small quotients of
Soergel bimodules, \arX{1605.01373}.

\bibitem{KK}
N.~Kowalzig and U.~Kr\"ahmer,
Batalin--Vilkovisky structures on Ext and Tor,
\arX{1203.4984}.

\bibitem{LQ}
A.~M.~Licata and H.~Queffelec,
\href{https://doi.org/10.24033/asens.2464}{Braid groups of type
ADE, Garside monoids, and the categorified root lattice},
\emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4)
\textbf{54} (2021), 503--548, \arX{1703.06011}.

\bibitem{Lip}
R.~Lipshitz, \href{https://doi.org/10.2140/obs.2022.5.265}{A
remark on quantum Hochschild homology},
\emph{Open Book Ser.} \textbf{5} (2022), \arX{2008.03155}.

\bibitem{Loday}
J.-L.~Loday, \emph{Cyclic Homology}, second ed.,
Grundlehren der mathematischen Wissenschaften \textbf{301},
Springer, 1998.

\bibitem{Cox}
G.~Lusztig, Coxeter orbits and eigenspaces of Frobenius,
\emph{Invent. Math.} \textbf{38} (1976/77), 101--159.

\bibitem{Lusztig}
G.~Lusztig, \emph{Characters of Reductive Groups over a Finite
Field}, Annals of Mathematics Studies \textbf{107},
Princeton University Press, 1984.

\bibitem{MT}
M.~Mackaay and D.~Tubbenhauer,
Two-color Soergel calculus and simple transitive \(2\)-representations,
\emph{Canad. J. Math.} \textbf{71} (2019), 1523--1566,
\arX{1609.00962}.

\bibitem{MY}
Y.~Mizuno and D.~Yang,
Derived preprojective algebras and spherical twist functors,
\href{https://doi.org/10.1112/blms.70127}{Bull. Lond. Math. Soc.},
\arX{2407.02725}.

\bibitem{ZFull}
Y.~Zhang, Cohomological concentration and Mackey filtrations
for Deligne--Lusztig induction,
\hexag{2612.06122v1} (2026).

\bibitem{ZGall}
Y.~Zhang, Positive braid galleries, the crossed half twist
and uniform recurrences,
\hexag{2612.06460v1} (2026).

\bibitem{ZCuts}
Y.~Zhang, Partial compactifications of Coxeter galleries and
unitary staircase series,
\hexag{2612.06461v1} (2026).
\end{thebibliography}
\end{document}